\documentclass[12pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amsthm,amssymb,amsrefs}
\usepackage[marginratio=1:1,totalwidth=15.75cm,totalheight=22.275cm]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{graphicx,xcolor}
\usepackage{orcidlink}
\usepackage[super]{nth}

\usepackage[shortlabels]{enumitem}

\newcommand*{\defeq}{\mathrel{\vcenter{\baselineskip0.5ex \lineskiplimit0pt
                     \hbox{\scriptsize.}\hbox{\scriptsize.}}}=}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Teich}{\operatorname{Teich}}

\newcommand{\id}{\operatorname{id}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{thm}[theorem]{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{defn}[theorem]{Definition}
\theoremstyle{remark}

\newtheorem*{remark*}{Remark}
\numberwithin{equation}{section}

\hypersetup{pdftitle={The transcendental Thurston Theorem},pdfauthor={Konstantin Bogdanov, Kostiantyn Drach, Nikolai Prochorov, Lasse Rempe}}
\begin{document}
\raggedbottom
\emergencystretch=1.5em
\title[The transcendental Thurston Theorem]{The transcendental Thurston Theorem}
\author[K. Bogdanov]{Konstantin Bogdanov\orcidlink{0000-0003-1973-0129}}
\address[K. Bogdanov]{Department of Mathematics, The University of Manchester,
Oxford Road, Manchester M13 9PL, United Kingdom and Department of Mathematics, Constructor University Bremen, Campus Ring 1, 28759 Bremen}
\email{konstantin.bogdanov@manchester.ac.uk}
\author[K. Drach]{Kostiantyn Drach\,\orcidlink{0000-0002-9156-8616}}
\address[K. Drach]{Departament de Matem\`atiques i Inform\`atica,
Universitat de Barcelona, Gran Via de les Corts Catalanes 585,
08007 Barcelona, Spain}
\email{kostiantyn.drach@ub.edu}
\author[N. Prochorov]{Nikolai Prochorov\,\orcidlink{0000-0001-9725-299X}}
\address[N. Prochorov]{Department of Mathematics, The University of Manchester,
Oxford Road, Manchester M13 9PL, United Kingdom}
\email{nikolai.prochorov@manchester.ac.uk}
\author[L. Rempe]{Lasse Rempe\,\orcidlink{0000-0001-8032-8580}}
\address[L. Rempe]{Department of Mathematics, The University of Manchester,
Oxford Road, Manchester M13 9PL, United Kingdom}
\email{lasse.rempe@manchester.ac.uk}
\date{Draft for discussion, 30 November 2026}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Ch}{\hat{\C}}
\newcommand{\Post}{\mathcal{P}}

%% Revision macros
%\newcommand{\lr}[1]{{\color{magenta}#1}}
%\newcommand{\chat}[1]{{\color{blue}#1}}

\begin{abstract}
 Thurston's topological characterisation of post-critically finite rational maps 
  has been a cornerstone of the dynamical study of polynomials and rational
  maps since the 1980s. Despite a number of advances, extensions to infinite-degree maps
  long required significant dynamical or function-theoretic assumptions.
  Van Strien very recently announced an AI-assisted proof of
  Thurston's theorem for transcendental entire functions. We extend this result further to obtain
  a complete Thurston characterisation theorem
  for post-singularly finite maps defined on an open subset of a compact Riemann surface,
  or more generally a compact complex one-dimensional manifold. 

More precisely, let $W$ be a proper open subset of a compact connected Riemann surface
$X$ of arbitrary genus. We prove that a post-singularly finite
quasiregular map from $W$ to $X$ has a holomorphic
realisation 
if and only if it has no Thurston obstruction. 

The proof also gives a new argument for the classical case of rational maps, which is of independent interest.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

\emph{One-dimensional holomorphic dynamics} studies the dynamical behaviour
 of a function of one complex variable. The most classical case is the iteration
 of a non-M\"obius non-constant rational self-map $f$ of the Riemann sphere $\Ch$.
 The basis of the theory was laid independently by Julia~\cite{juliamemoir} and
 Fatou~\cite{fatoumemoirs} in the early \nth{20} century. They observed,
 in particular, that an important role is played by the orbits of the 
 critical values of the function $f$. 

Holomorphic dynamics experienced a revival in the 1980s, with a number of new methods introduced to the field. One of the key results obtained during this time
was William Thurston's characterisation of post-critically finite (pcf) rational maps.
(Its first published proof was given by Douady and Hubbard~\cite{DH} in 1993.) This result forms part of Thurston's broader geometrisation programme, which also includes his classification of surface automorphisms and his hyperbolisation theorems for $3$-manifolds.

A rational map is pcf if every critical value is eventually
periodic; in some sense, this is the simplest kind of dynamical behaviour
possible. The structure of the set of
pcf rational maps captures important information about the
space of \emph{all} rational functions in question. For example, 
the collection  of pcf quadratic polynomials
plays a central role in the combinatorial description of the
Mandelbrot set; see~\cites{SchleicherInternal,SchleicherRays} for a discussion. 

Thurston's theorem provides a purely topological characterisation of pcf rational maps. Informally, it makes it possible to construct a rational dynamical system by first 
building a
topological model. Given an orientation-preserving branched covering $g$ of
the sphere with finite post-critical set, one asks for a rational map with
the same dynamics~-- that is, one that is conjugate to $g$ up to
isotopy relative to the post-critical set.\footnote{This is equivalent
to the notion of \emph{combinatorial equivalence} that we define below;
compare p.~51, Definitions~2.2.3 and~2.2.6, and Remark~2.2.7 of \cite{Prochorov}.} 
Thurston gives a topological criterion that determines
(except for certain well-understood
examples)  whether $g$ 
can be realised: the absence of what is now called a \emph{Thurston obstruction}.
(See Definition~\ref{defn:obstruction} below.) 
% In the hyperbolic orbifold
% case Thurston reduced this question to the behaviour of simple closed
% curves under pull-back, and proved uniqueness up to M\"obius conjugacy
% \cite{DH}. One application is to the mating of polynomials, where one
% starts by gluing together the dynamics of two polynomials and asks
% whether a rational map realises the resulting model \cite{Tan}.

% The basic calculation can be made on an annulus. If an annulus of modulus
% $m$ has a preimage which covers it with degree $d$, the preimage has
% modulus $m/d$. Several such preimages can belong to the same homotopy
% class, in which case their moduli add to give a lower bound for the
% modulus in that class. A Thurston obstruction records when this
% calculation can be repeated indefinitely on a finite family of curves.

 \subsection*{Transcendental Thurston theory}
The iteration of transcendental entire functions $f\colon\C\to \C$ and of
 transcendental meromorphic functions $f\colon\C\to\Ch$ has also received
 much attention; we refer to~\cite{bergweilersurvey} for an introduction.
 Here the set of \emph{critical values} must be augmented by the set 
 of \emph{asymptotic values}; compare~\cite{bergweilersurvey}*{Section~4.3}. 
 A function is \emph{post-singularly finite} (psf) if it has only finitely many
 critical and asymptotic values, and each of these has a finite orbit.
 The latter means that the value $v$ is eventually periodic, or
 $f^n(v)=\infty$ for some $n\geq 0$. 

  It is a natural question whether a version of Thurston's theorem holds in 
  the transcendental setting; this question has been the subject 
  of intensive investigation in the past three decades.
  For exponential maps, the question seems to have been
  first raised in~\cite{hubbardschleicher}*{Section~8}, and was resolved 
  by Hubbard, Schleicher and Shishikura~\cite{HSS} in an early milestone for 
  the field. An extension of this result to
  structurally finite entire and meromorphic functions has been announced by
  Shemyakov and Schleicher; see~\cites{shemyakovthesis,SchleicherShemyakov2025}. The second author and Dudko~\cite{drachdudko} obtained a version of
  Thurston's theorem for a large class of finite-order entire functions, as a 
  consequence of a more general result about the approximation of these functions
  by suitable polynomials. The third author~\cite{Pfour} obtained a characterisation for a large class of meromorphic functions with four post-singular points.
  Very recently, van Strien announced AI-assisted proofs of the full realisation
  theorem for real transcendental
  entire functions~\cite{strienreal} and for all post-singularly finite
  transcendental entire functions~\cite{vanStrien}.

 We extend the latter result to the setting of meromorphic functions. 
   Let $\Sigma$ be a topological $2$-sphere, and $e\in \Sigma$ be a point. A
   (non-constant) \emph{topologically meromorphic map} is a continuous, open, discrete and orientation-preserving
   function $f\colon \Sigma\setminus\{e\}\to \Sigma$.
   %%% This reference should appear somewhere in the mathematical part,
   %%% but I don't think it's needed for the exposition: \cite{LuistoPankka}*{Theorem~1.3 and Remark~1.4}. 
   A point $s\in \Sigma$ is 
   \emph{regular} if it has a neighbourhood $U$ such that
   $f$ maps every connected component of $f^{-1}(U)$ onto $U$ as an 
   unbranched covering map; otherwise $s$ is a
   \emph{singular value}. The set of singular values is denoted 
   by $S(f)$; a function $f$ is \emph{post-singularly finite}
   if the \emph{post-singular set}
   \begin{equation}\label{eqn:postsingular} \Post(f) \defeq \bigcup_{j\geq 0} f^j(S(f))
   \end{equation} is finite.\footnote{
   Usually, $\Post(f)$ is defined to be the \emph{closure} of the set 
   in~\eqref{eqn:postsingular}. Since we are only interested in the case
   where $\Post(f)$ is finite, we omit the closure here.}
   \begin{remark*}[Absconding singular values]
     For a  given $s\in S(f)$, there may be some $j_0\geq 0$ such that
   $f^{j_0}(s) = e$; then $f^j(s)$ is undefined for $j>j_0$. In this case, we
   say that $s$ is \emph{absconding}. Note that the forward orbit 
   $\{s , f(s),\dots, f^{j_0}(s)\}$ of an
   absconding singular value is finite by definition, and is included in~$\Post(f)$.
   \end{remark*}
   
 We say that such $f$ is \emph{of parabolic type} if 
  there are orientation-preserving homeomorphisms $\phi,\psi\colon \Sigma\to\Ch$ with $\psi(e)=\infty$ and
  a meromorphic function $h\colon \C\to\Ch$ such that
    \begin{equation}\label{eqn:equivalence} \phi\circ f = h\circ \psi.\end{equation}
  (This is equivalent to the classical condition that the \emph{line complex} of
   $f$ is parabolic; see~\cite{EremenkoType2023}*{Sections~1 and~3} and \cite{Pfour}*{Section~2.2}.)
   
  Suppose that  
  $\phi$ is isotopic to $\psi$ relative to $\Post(f)$; then $h$ is 
  a post-singularly finite meromorphic function. In this case, we say that
  $h$ and $f$ are \emph{combinatorially equivalent}; if such 
  meromorphic $h$ exists, the map $f$ is called \emph{realisable}. We prove
  the following theorem.

\begin{theorem}[Topological characterisation of psf meromorphic functions]\label{thm:meromorphic}
Let $f\colon \Sigma\setminus\{e\}\to \Sigma$ be a post-singularly finite
topologically meromorphic map of infinite degree and parabolic type.
Then $f$ is combinatorially equivalent
to a meromorphic function
$h\colon\mathbb C\to\widehat{\mathbb C}$ if and only if it has no
Thurston obstruction. The map $h$ is unique up to affine conjugacy. 
\end{theorem} 
\begin{remark*}
\begin{enumerate}[(a)]
  \item As in the rational case, a Thurston obstruction is a certain topological
   invariant: a stable multicurve whose transition matrix has leading eigenvalue
    $\geq 1$. We refer to Definition~\ref{defn:obstruction} for the formal
    definition. 
    \item If $f$ omits $e$, it is a topological entire function of parabolic type.
     In this setting a Thurston obstruction exists
     if and only if a \emph{Levy cycle} does; see
     \cite{shemyakovthesis}*{Proposition~1.1.16},
     \cite{vanStrien}*{Lemma~4.A} and the remark following
     Definition~\ref{defn:Levycycle}. The argument is the same as in the
     polynomial case (see \cite{HubbardTeich2}*{Theorem~10.3.7} and
     \cite{BelkMargalitWinarski}*{Appendix~B}). In particular,
     Theorem~\ref{thm:meromorphic} implies the main theorem of~\cite{vanStrien}. 
     \end{enumerate}
\end{remark*} 

\subsection*{Finite-type maps}
 Assume that the topologically meromorphic function $f$ is a \emph{quasiregular} function. That is, assume $\Sigma=\Ch$ and $e=\infty$, and that
 $f\colon \C\to\Ch$ is the pre-composition of a meromorphic function with
 a quasiconformal self-map of $\C$. Then 
 $f$ is automatically of parabolic type. Conversely, it is well-known that
 every post-singularly finite topologically meromorphic function as above is combinatorially equivalent
 to a quasiregular map. Hence we could have formulated Theorem~\ref{thm:meromorphic}
 for quasiregular functions instead, in which case the parabolic-type assumption
 becomes superfluous. 
 % ; indeed, it is well-known that
 % $f = h\circ \psi$ for a meromorphic function $h$ and a quasiconformal homeomorphism
 % $\psi$; see the Sto\"ilow factorisation theorem in \cite{LuistoPankka}*{p.~305}. 

 This idea allows an extension of the realisation question even to 
  functions that are defined only on a small subset of the Riemann sphere,
  or of some compact Riemann surface $X$. This is the context of Adam
  Epstein's theory of \emph{finite-type maps}; see~\cites{Epstein,AstorgFinite,Astorg}. 

 More precisely, let $\Sigma$ be a compact Riemann surface of arbitrary genus $g\geq 0$. 
  Let $f\colon \Omega \to \Sigma$ be a quasiregular map, 
  where $\Omega\subseteq \Sigma$ is open. We say that $f$ is of \emph{finite type} if it is open (i.e., non-constant on each component), has no isolated removable singularity, and has only finitely many singular values. Here the
  definition of the set $S(f)$ of singular values carries over verbatim from the case of meromorphic
  functions (see also~\cite{eremenkosingularvalues}), as does
  that of the post-singular set $\Post(f)$. The function $f$ is post-singularly
  finite if it is of finite type and $\Post(f)$ is finite. 

A few years ago, the fourth author speculated that a natural 
 transcendental version of Thurston's theorem should be formulated in the
 general context of post-singularly finite finite-type maps. 
 The third author outlined the
 general set-up in~\cite{Prochorov}*{\S6.4}, as follows. 

\begin{defn}[Realisation of finite-type quasiregular maps]
 Let $f\colon \Omega\to \Sigma$ be a post-singularly finite quasiregular map.
  Let $A$ be a finite set containing $\Post(f)$ such that
  $f(A\cap\Omega)\subset A$. We say that $f$ is \emph{realised relative to $A$}
  if there exist a compact complex one-manifold $X$, an open set
 $W\subset X$, a holomorphic function $h\colon W\to X$ and quasiconformal homeomorphisms $\phi,\psi\colon \Sigma\to X$ such that 
 \begin{enumerate}[(a)]
  \item $W=\psi(\Omega)$;
  \item the complex dilatation of $\psi$ vanishes almost everywhere on $\Sigma\setminus\Omega$;
  \item $\phi$ and $\psi$ are isotopic relative to $A$;
  \item $\phi\circ f = h\circ \psi$ on $\Omega$.
 \end{enumerate}
\end{defn}
When the marking is omitted we take $A=\Post(f)$. We call $f$
\emph{realisable relative to $A$} if such a realisation exists.
For disconnected $\Sigma$, condition~(c) in particular requires the
two markings to send each component to the same component of $X$.

The main theorem of this paper is the following, which implies Theorem~\ref{thm:meromorphic}. 

\begin{samepage}
\begin{theorem}[Transcendental Thurston theorem]\label{thm:main}
Let $f\colon \Omega\to \Sigma$ be a post-singularly finite quasiregular map of finite type as above, with $\Sigma$ connected and $\Omega\subsetneq \Sigma$. Then $f$ is realisable if and only if it has no Thurston obstruction. In the realisable case, the function $h$ is
unique up to conformal conjugacy. 
\end{theorem}
\end{samepage}
\begin{remark*}
The assumption $\Omega\subsetneq \Sigma$ excludes the classical case of rational
 functions. However, with minor modifications, our argument also gives 
 a new proof in this classical case. That is, 
  suppose that $\Sigma$ is the sphere and $f\colon \Sigma\to\Sigma$ is
  a post-critically finite branched covering of degree at least two.
  Assume furthermore that $f$ does not lift to an unbranched self-covering of a torus under 
   a double cover. (That is, $f$ does not have orbifold signature (2,2,2,2) in the 
   sense of Douady--Hubbard; see Section~9, and in particular Lemma~9.4, of~\cite{DH}.) 
  Then we prove that the conclusions of Theorem~\ref{thm:main} hold. Compare
   Section~\ref{sec:rational}.
\end{remark*}

\subsection*{Examples of holomorphic finite-type maps}
 Every rational map $\Ch\to\Ch$ and every finite-type meromorphic map $\C\to\Ch$ is
 a finite-type map. The composition of two finite-type maps is again a finite-type map. 
 For non-classical examples,
 consider any holomorphic 
 universal covering $h\colon U\to\Ch\setminus P$, where $U\subset \Ch$ is 
 simply connected and $3\leq \# P < \infty$; this is a finite-type map
 when considered as a function $h\colon U\to\Ch$. An important class of examples
 is given by parabolic renormalisations of finite-type maps. This family plays
 an important role in the study of the Mandelbrot set; see~\cites{kapiamba,KapiambaRenorm}.

 Bishop and the fourth author~\cite{BishopRempe} have shown that for every open
 $U\subset \Ch$ (and, indeed, for any non-compact Riemann surface $U$), there exist
  many meromorphic functions $h\colon U\to\Ch$ with $\# S(h) = 3$.  
  Finite-type maps with range of higher genus can easily be constructed 
  by compositions; for example, the map on the torus in Figure~\ref{fig:PSF} 
  is obtained from the Klein $j$-invariant on the universal cover of an essential annulus in the square torus, followed by projection from $\C$ to $\C/(\mathbb Z+i\mathbb Z)$. 

Theorem~\ref{thm:main} now allows the construction of post-singularly finite
 functions in all of these families. Indeed, let
 $h_0\colon W\to X$ be a holomorphic finite-type map, let $A\supset S(h_0)$ be a 
 finite subset of $X$, and let $\phi\colon X\to X$ be a quasiconformal
 homeomorphism with $\phi(h_0(A\cap W))\subset A$ and $\phi(S(h_0))\subset A$. Then 
 $\phi\circ h_0$ is a post-singularly finite  quasiregular map of finite type;
 if it has no Thurston obstruction, it is realised. 
 See Figure~\ref{fig:PSF} for some examples of post-singularly finite finite-type
 maps. 

\begin{figure}
     \includegraphics[width=.49\textwidth]{Disc.png}\hfill%
     \includegraphics[width=.49\textwidth]{Round-annulus.png}\\
     \includegraphics[width=.49\textwidth]{Square-torus.png}\hfill
     \includegraphics[width=.49\textwidth]{Quadratic-horn-map.png}
\caption{\label{fig:PSF} Four examples of psf finite-type maps. The first is
a precomposition of the Klein $j$-invariant with a M\"obius transformation; the second
is a map on a round annulus defined by pre-composition of the $j$-invariant and
a branched covering map. The third map is defined on an essential sub-annulus of the square
torus, and the fourth is a horn map for $z^2+1/4$. In each picture, the complement of the domain of definition is in light grey, 
 its iterated preimage components are shown in white, and the preimages of the boundary
 of the domain of definition are shown in black.}
\end{figure}

\subsection*{Further extensions: disconnected range and marked points}
 Epstein's definition of finite-type maps is more general than the one
  stated above: he does not require the range to be connected, but allows
  a general compact complex one-manifold, i.e., a finite union of
  Riemann surfaces. As we discuss in Section~\ref{sec:disconnected}, we can
  deduce this more general case from Theorem~\ref{thm:main}. 

 Moreover, throughout all of the above, we can replace $\Post(f)$ with 
  a potentially larger finite set $A$ of marked points satisfying $f(A\cap\Omega)\subset A$. 
  In particular, we obtain notions of 
   realisation \emph{relative to the marking $A$}, and
   of Thurston obstructions relative to $A$. For the latter,
see also Definition~\ref{defn:obstruction} below. Compare
  \cite{ProchorovMarked}*{Definitions~2.12 and~2.15}. 

\begin{samepage}
\begin{thm}[Marked Thurston theorem for compact one-manifolds]\label{thm:disconnected}
 Let $f\colon \Omega \to \Sigma$ be a post-singularly finite quasiregular map
  of finite type, where $\Sigma$ is a compact complex one-manifold, 
  and $\Omega\subset \Sigma$ is open. Let $A\subset \Sigma$ be finite
  with $S(f)\subset A$ and $f(A\cap \Omega)\subset A$. 

  Additionally, assume the following. For every connected component $X$ of 
   $\Sigma$, if there is $n\geq 1$ such that $f^n$ is defined on $X$ and
   $f^n(X)=X$, then $X$ is a sphere, $f^n|_X$ has degree at least two, and 
   moreover does not lift to an unbranched self-covering of a torus under 
   a double cover. 

 Then $f$ is realised relative to $A$ by a holomorphic finite-type map $h$ if and only if 
  it has no Thurston obstruction relative to $A$. If it is realised, the map $h$ is unique
  up to conformal conjugacy. 
\end{thm}
\end{samepage}

Let us now give the deferred definition of a Thurston obstruction, in the above 
 general context. Let $f\colon \Omega \to \Sigma$ be a quasiregular 
 finite-type map, where $\Sigma$ is a compact complex one-manifold and
  $\Omega\subset \Sigma$ is open, and let $A\supset S(f)$ be a finite
  forward-invariant set
  of marked points.
  
\begin{defn}[Thurston obstruction]\label{defn:obstruction} A simple closed curve in $\Sigma \setminus A$ is \emph{essential} if it bounds no disc containing at most one marked point. 
A \emph{multicurve} is a collection of finitely many distinct isotopy classes (relative to $A$) of disjoint essential simple closed curves. 

A multicurve is \emph{stable} if every essential closed preimage of each of its curves belongs to the multicurve. For a stable multicurve $\Gamma$, we form its
\emph{transition matrix} $T(\Gamma) = (T_{\alpha,\beta}(\Gamma))_{\alpha,\beta\in\Gamma}$ as follows: 
\begin{equation}\label{eq:matrix}
 T_{\alpha\beta}(\Gamma)\defeq
 \sum_{\substack{\delta\text{ component of } f^{-1}(\beta)\\
                  \delta\text{ closed},\ [\delta]=\alpha}}
        \frac{1}{\deg(f\colon\delta\to\beta)}.
\end{equation}
(Here, $[\delta]$ denotes the isotopy class of the curve $\delta$.)
A nonempty stable multicurve with spectral radius $\rho(T(\Gamma))\geq 1$ is a \emph{Thurston obstruction} for $f$ relative to $A$. When $A=\Post(f)$, we simply say
that $\Gamma$ is a Thurston obstruction for $f$.

 A \emph{Levy cycle}\label{defn:Levycycle} is a cyclically ordered collection of pairwise distinct and
 pairwise disjoint isotopy 
  classes (relative to $A$) of essential simple closed curves such that 
  each class has a degree-one preimage isotopic to its predecessor. 
\end{defn}
\begin{remark*}
\begin{enumerate}[(a)]
 \item  When $f\colon \C\to\Ch$ is meromorphic, it is easy to see that
   the sum in~\eqref{eq:matrix} has only
   finitely many terms for every pair of $\alpha$ and $\beta$. In our
   general setting, the sum may have infinitely many terms, but even in that
   case, the sum converges to a finite value. See Section~\ref{sec:modulus}. 
   \item Every Levy cycle can be extended to a stable multicurve by inductively adding
    all its essential closed  preimage components. This multicurve is necessarily
    a Thurston obstruction (consider a vector with an entry of $1$
    for every element of the cycle, and $0$ for all other curves).  
\end{enumerate}
\end{remark*}

\subsection*{Structure of the article}
 The main part of the paper deals with the proof of Theorem~\ref{thm:main} (more precisely, we prove a version
 that allows additional marked points as in Theorem~\ref{thm:disconnected}; see  Theorem~\ref{thm:mainmarked}). 
  As in Thurston's original proof, the key underlying mechanism is 
  iterated \emph{pull-back} of conformal structures on the surface $\Sigma$ under
  our map $f$. We introduce the definition of the pull-back map in our setting 
  in Section~{\ref{sec:iteration}}, and prove the fundamental result that
  realisability is equivalent to the existence of a fixed point of this map.
  These results and concepts are well known to experts; we include them
  for completeness of exposition, and to fix notation.

 Section~\ref{sec:idea} gives an overview of the proof of the theorem. 
  In particular, we discuss why a Thurston obstruction leads to non-realisability,
  and extend this idea to define \emph{generalised obstructions}, which are certain 
  \emph{measured foliations}. (Measured foliations generalise weighted collections
  of simple closed curves, and are a standard tool in the study of Teichm\"uller space.) 
  Section~\ref{sec:modulus} briefly reviews the theory of measured foliations
  and the notion of extremal length for such foliations. Section~{\ref{sec:ray}} proves the existence of generalised 
  obstructions for non-realisable maps. This follows
  from \cite{vanStrien}*{Theorem~2.1} (which uses different terminology). We prove
  a formally weaker (but equivalent) statement, with a simpler
  proof.

 Sections~\ref{sec:cylinders} to {\ref{sec:exit}} contain the remaining details of the argument
  outlined in Section~\ref{sec:idea}. The proof of
  Theorem~\ref{thm:main} is in Section~\ref{sec:connected-proof}.
  In Section~\ref{sec:meromorphic} we deduce
  Theorem~\ref{thm:meromorphic} from Theorem~\ref{thm:main}, and
  in Section~\ref{sec:rational} we describe the modifications needed for
  the classical rational version of the theorem. Section~\ref{sec:disconnected} 
  deduces Theorem~\ref{thm:disconnected} from the connected case. Finally, 
  Section~\ref{sec:canonical} is an addendum that shows that, in the 
  obstructed case, there always exist
  curves whose lengths tend to zero under iteration of the pull-back map, and hence
  that every obstructed map has a {canonical obstruction} in the 
  sense of Pilgrim~{\cite{Pilgrim}}. We note that these results are not required for the 
  proof of the main theorems.

\subsection*{Authors' statement on the use of generative AI}
The third and fourth authors had previously announced a Thurston
characterisation theorem for any post-singularly finite Belyi function defined
on an open subset of the sphere, with bounded
local degrees; see~\cite{ProchorovRempe2026}. Here a Belyi function is a map with three
critical values and no asymptotic values; compare~\cite{BishopRempe}.
The first, third and fourth authors had also been investigating Thurston's theorem
for finite-type maps with absconding singular values. 
Following the appearance of van Strien's preprint~\cite{vanStrien}, they
used ChatGPT to investigate whether their
ideas could be combined with his to prove a characterisation theorem for
general finite-type maps. ChatGPT produced a proof. Independently, the
second author obtained an AI-assisted proof for meromorphic
functions. We (all authors) subsequently worked with the AI agent
to simplify the arguments and develop a more conceptual presentation. In particular,
we suggested the interpretation of certain measured foliations as ``generalised
Thurston obstructions''. 
The present manuscript is the result of that process.

In this version, the introduction was written by us, with
editorial assistance from AI. Section 2 was drafted 
by AI, but significantly revised by the authors to reach its
current form. The remaining sections were drafted
entirely by AI, based on our prompts and suggestions for the
organisation of the proof. In particular, we 
suggested a conceptual overview of the proof, which is described in Section~\ref{sec:idea}. Only the first sub-section
of Section~\ref{sec:idea} was corrected by hand by the authors.

We also used Anthropic's Claude to review a draft of the manuscript.
Its report identified points in the proofs that needed further
justification and suggested improvements to the exposition and
references. We revised the manuscript in response to these comments.

We believe that the proof of a transcendental version of Thurston's theorem is 
 an 
 important milestone that deserves to be explained in a carefully written
 article that brings out the underlying ideas clearly for human readers, and we will
 continue to revise the manuscript in this spirit. Nonetheless, we hope that making the 
 current, mostly AI-written, account available now may also be of benefit to the
 community, particularly those who wish to explore the proof further
 with AI assistance.

A Lean 4 formalisation of the results of the paper is in progress and will be
made available when it has completed~\cite{TranscendentalThurstonLean}.

\subsection*{Acknowledgements}
We thank the Dame Kathleen Ollerenshaw Trust for funding the DKO Workshop
and Summer School on Transcendental Thurston Theory, held at the
University of Manchester on 26--29 August 2025, where a number of the
collaborations that led to the current article were started. 

\section{The pull-back map}\label{sec:iteration}

Throughout the paper, we use standard concepts, terminology and
results from the theory of quasiconformal mappings and Teichm\"uller spaces,
 as described for example in~\cite{HubbardTeich1}. 
We begin by noting the
following well-known  characterisation of quasiregular maps. 

\begin{lemma}[Factorisation of $f$]\label{lem:factorisation}
  Suppose that $f\colon \Omega\to \Sigma$ is a 
   quasiregular map, where $\Sigma$ is a compact Riemann surface
   and $\Omega$ is an open subset of another compact Riemann
   surface $Y$. There are a compact Riemann surface $\tilde{Y}$, a quasiconformal homeomorphism
   $\psi\colon Y\to \tilde{Y}$ and a  holomorphic function 
   $h\colon W\defeq \psi(\Omega)\to\Sigma$ such that 
   \[ f = h\circ \psi,\]
   and such that the Beltrami coefficient of $\psi$ vanishes almost everywhere on $Y\setminus\Omega$. 
\end{lemma}
\begin{proof}
    We may assume that $f$ is open. Indeed, suppose that
     the result holds for  the restriction of $f$ to the union of
     those connected components of $\Omega$ on which $f$ is non-constant.
     For any other connected component $V$ of $\Omega$, we 
     extend the resulting $h$ to $\psi(V)$ as the constant (hence holomorphic) function
     $h\defeq f\circ (\psi|_V)^{-1}$. 
     
     Let $\mu$ be the Beltrami differential on 
$Y$ that agrees with the Beltrami differential of $f$ on $\Omega$, and
vanishes elsewhere. In other words, $\mu$ defines a complex structure 
that agrees with the pull-back of the complex structure of $\Sigma$ on 
the domain, and retains the original structure outside $\Omega$. 
The measurable Riemann mapping theorem \cite{HubbardTeich1}*{\S4.6} gives
a compact Riemann surface $\tilde{Y}$ and a quasiconformal
homeomorphism $\psi\colon Y\to \tilde{Y}$ whose complex dilatation agrees with $\mu$
almost everywhere. Then 
$h\defeq f\circ\psi^{-1}$ is holomorphic on $W=\psi(\Omega)$ and the complex dilatation
of $\psi$ vanishes almost everywhere outside $\Omega$, as claimed.
\end{proof}
 
From now until the end of Section~\ref{sec:exit}, we fix a connected
compact Riemann surface $\Sigma$ of genus $g$, a quasiregular
finite-type map $f\colon\Omega\to\Sigma$, where $\Omega$ is a nonempty
proper open subset of $\Sigma$, and a finite set $A\subset\Sigma$
containing $S(f)$ such that $f(A\cap\Omega)\subset A$.
Our goal is to prove the marked version of Theorem~\ref{thm:main}:
\begin{thm}[Marked Thurston's theorem for finite-type maps on a Riemann surface]
\label{thm:mainmarked}
 The map $f$ is realisable relative to $A$ 
   if and only if it has no Thurston obstruction relative to $A$.
   In the realisable case, the holomorphic realisation is unique up to
   conformal conjugacy.
\end{thm}
Note that the case $A=\Post(f)$ gives Theorem~\ref{thm:main}. 

We first observe that our assumptions imply that 
the surface $\Sigma\setminus A$ is hyperbolic.

\begin{lemma}\label{lem:marked-hyperbolic}
Under the standing assumptions, $2g-2+\#A>0$.
\end{lemma}
\begin{proof}
 Suppose, to the contrary, that $2g-2+\#A\le0$.
 Apply Lemma~\ref{lem:factorisation} and write $Y$ for the surface
 denoted there by $\tilde{Y}$. Set 
  $B \defeq \psi(A)$ and $V\defeq W\setminus h^{-1}(A)$. 
  Then $\#B=\#A$, $h(B\cap W)\subset A$, $V\subset Y\setminus B$, and 
$h\colon V\to \Sigma\setminus A$ is an unbranched covering map. Since $\Sigma\setminus A$ is either a torus or an at most twice-punctured sphere, every connected component of $V$
is conformally equivalent to the sphere, the plane, the twice-punctured sphere, or a torus. 
The case of the sphere and the 
torus is excluded by the assumption $\Omega\subsetneq \Sigma$.
This excludes the unmarked sphere, whose connected coverings are
spheres. It also excludes the unmarked torus, since the other possible
covering surfaces, the plane and the twice-punctured sphere, cannot
embed conformally in a torus. Thus $g=0$ and $\#A\ne0$. If $g=0$ and $\#A=1$, then $h$ would be a conformal isomorphism, and
hence extend to a M\"obius transformation of the sphere. This contradicts the assumption
that $f$ has no removable singularities.

The only remaining case is $g=0$ and $\#A = \#B =2$.
Since $V\subset Y\setminus B$, a component of $V$ cannot be conformally
equivalent to the plane, and we must have $V=Y\setminus B$. 
Then $h$ and $f$ extend to
finite-degree branched
coverings of spheres, again contradicting the assumption of non-removability of
singularities.  
% For any component $U$ of $W$, the restriction
% \[
%  h\colon U\setminus h^{-1}(A)\longrightarrow\Sigma\setminus A
% \]
% is a connected covering of infinite degree. Indeed, removing
% the discrete set $h^{-1}(A)\cap U$ does not disconnect $U$.
% The islands property for finite-type maps
% \cite{Epstein}*{Proposition~9, p.~88}, applied to the proper
% domain $U\subset Y$, gives infinitely many preimages of every
% regular value. Here the absence of isolated removable
% singularities is part of the finite-type hypothesis.
%
% If $g=0$ and $\#A\le1$, the target of this covering is simply
% connected, so its degree would be one. If $g=0$ and $\#A=2$,
% the connected infinite-degree cover of the twice-punctured
% sphere is conformally the plane. A domain in the sphere $Y$
% conformally equivalent to the plane has one-point complement.
% Since $W$ is proper, it follows that
% $W=U\setminus h^{-1}(A)=Y\setminus\{e\}$ for some point $e$.
% Thus $h$ omits $A$. Forward invariance gives $B\cap W=\varnothing$,
% which is impossible because $\#B=2$.
%
% Finally, if $g=1$ and $A=\varnothing$, the proper domain $U$
% in the torus $Y$ is hyperbolic. It cannot cover the torus
% $\Sigma$, whose universal cover is the plane.
\end{proof}

We now dispose of the case $g=0$ and $\#A=3$.
Let $Y$, $\psi$ and $h$ be as in Lemma~\ref{lem:factorisation}. 
Since $\Sigma$ and $Y$ are both spheres, we can identify them with the usual
Riemann sphere $\Ch$, and find a M\"obius transformation $M$ such that 
$M\circ \psi = \id$ on $A$. Then $M\circ \psi \colon\Ch\to\Ch$ fixes $A$ and is isotopic to the identity relative to $A$
\cite{FarbMargalit}*{Proposition~2.3}.
Thus $h\circ M^{-1}$ is a holomorphic realisation of $f$.
There are no essential curves on $\Sigma\setminus A$, and hence no
Thurston obstruction. To show uniqueness, we use the following general fact. 
\begin{lemma}[Lifting isotopies]\label{lem:lifts}
    Suppose that $f_1\colon \Omega_1\to \Sigma_1$ and $f_2\colon \Omega_2\to \Sigma_2$
     are open quasiregular maps, where  
     $\Sigma_j$ is a compact Riemann surface and $\Omega_j$ is an open subset of
     a compact Riemann surface $Y_j$ for each $j=1,2$. 
     
    Suppose that there are quasiconformal homeomorphisms
    $\phi\colon \Sigma_1\to \Sigma_2$ and $\psi\colon Y_1\to Y_2$ such that 
     $\psi(\Omega_1)=\Omega_2$ and \[ \phi\circ f_1 = f_2 \circ \psi.\]
     Suppose that 
     $\tilde{\phi}\colon \Sigma_1\to \Sigma_2$ is a quasiconformal homeomorphism  isotopic to 
     $\phi$ relative to a finite set $A_1\supset S(f_1)$.
     
     Then there exists a quasiconformal
     homeomorphism $\tilde{\psi}\colon Y_1\to Y_2$ isotopic to
     $\psi$ relative to $f_1^{-1}(A_1)\cup (Y_1\setminus \Omega_1)$ such that 
      \[ \tilde{\phi}\circ f_1 = f_2 \circ \tilde{\psi}. \]
\end{lemma}
This lemma is
not new, but we do not know of a reference for the case 
of general surfaces and quasiregular maps in the published
literature. 
For the reader's convenience, we 
provide a proof below. First, however, let us see that it does indeed imply uniqueness in
the case $g=0$ and $\#A = 3$. If $h_1$ and $h_2$ were two different holomorphic
realisations, they would be combinatorially equivalent: $\phi\circ h_1 = h_2\circ \psi$,
where the quasiconformal isomorphisms
$\phi$ and $\psi$ agree on the marked set $A_1$ for $h_1$. By conjugating
$h_1$ and $h_2$ by suitable M\"obius transformations, we can easily make sure that $A_1=\{0,1,\infty\}$, and
that $\phi$ and $\psi$ are isotopic to $\id$ relative to $A_1$. By Lemma~\ref{lem:lifts}, 
 we lift the isotopy between $\phi$ and $\id$ to an isotopy between $\psi$ and
 $\tilde{\psi}$. Here $\tilde{\psi}$ is a quasiconformal isomorphism with
 $h_1 = h_2\circ\tilde{\psi}$. Since $h_1$ and $h_2$ are holomorphic,
 $\tilde{\psi}$ is conformal on the domain of $h_1$. Outside this domain
 it agrees with $\psi$, whose complex dilatation vanishes almost everywhere
 by the definition of the realisations. Hence $\tilde{\psi}$ is conformal
 everywhere, and is a M\"obius transformation. It fixes $A_1$ by forward
 invariance and the relative-set assertion of Lemma~\ref{lem:lifts}.
 Thus $\tilde{\psi}=\id$, as required.
 This argument shows that Theorem~\ref{thm:mainmarked} holds when $g=0$ and
  $\#A = 3$.

\begin{proof}[Proof of Lemma~\ref{lem:lifts}]
 The claim is trivial if $\Omega_1=\emptyset$: take $\tilde{\psi}=\psi$. First note that by Lemma~\ref{lem:factorisation}, 
 we may assume
 that $f_1$ is holomorphic. Indeed, write $f_1 = h\circ \hat{\psi}$;
 then $\phi\circ h = f_2\circ\psi\circ\hat{\psi}^{-1}$; the claim  
 of the lemma for $f_1$ and $f_2$ follows from that for $h$ and $f_2$
 by pre-composition with $\hat{\psi}$.
 Similarly, it is enough to consider the case where $f_2=f_1$ and $\phi=\psi=\id$. Indeed, 
  we can deduce the general case by considering the map
   $\phi^{-1}\circ \tilde{\phi}$, which is isotopic to the identity, and postcompose
   the corresponding isotopy in the domain by $\psi$.

 So from now on we assume that the above simplifications hold, 
  and suppress the subscripts.  Suppose first that $Y\setminus \Omega$ is totally disconnected, which is the 
 case for transcendental meromorphic functions and their iterates. 
 In this case, the argument is purely topological: we need only assume that
 $\tilde{\phi}$ is a homeomorphism isotopic to the identity. 

 Set $\Sigma^*\defeq \Sigma\setminus A$ and $V\defeq f^{-1}(\Sigma^*) = \Omega \setminus f^{-1}(A)$. Then $f\colon V\to\Sigma^*$
 is a covering map. It follows
  that we can lift the isotopy between $\id$ and $\tilde{\phi}$ to an isotopy
  between $\id|_V$ and a homeomorphism $\tilde{\psi}\colon V\to V$. The isotopy
  extends to an isotopy of $V$ together with the space of \emph{topological ends} of $V$;
  the space of ends of any surface is totally disconnected, so the isotopy fixes these
  ends pointwise. (See~\cite{Peschke}*{\S1, discussion of Theorem~2} or~\cite{Beguinetal}*{Remark~3.7}.) Under our assumption, the space of ends is just the 
  set of boundary components of $V$ in $Y$.

 In conclusion, we obtain an isotopy between $\id$ and a homeomorphism 
  $\tilde{\psi}\colon Y\to Y$ that is the identity outside $V$ and satisfies
  $f\circ\tilde{\psi}=\tilde{\phi}\circ f$. (See also \cite{Beguinetal}*{\S1.4(c)}.) If $\tilde{\phi}$ is quasiconformal,
  then $\tilde{\psi}$ is quasiconformal on $V$ by the functional relation. Then
$\tilde{\psi}$ is also quasiconformal on $Y$ by Royden's glueing lemma~\cite{RempeRigidity}*{Proposition~2.10}.

 In the general case, we obtain the same fact by lifting to the universal covers.
  We can assume that $\Sigma^*$ is hyperbolic; otherwise $\#(Y\setminus \Omega) \leq 2$,
  and the previous argument applies. 
 It is possible to choose the isotopy between $\id$ and $\tilde{\phi}$ to be  \emph{uniformly quasiconformal}; i.e., all intermediate maps are quasiconformal and their maximal dilatations
 are uniformly bounded. (This follows from~\cite{MS}*{Theorem~4.1} or the
 proof of~\cite{HubbardTeich1}*{Proposition~6.4.9}, together with the fact that
 the \emph{ideal boundary} of $\Sigma^*$ is empty.)
  
  Let $\tilde{\Sigma}^*$ be the universal covering surface of $\Sigma^*$, with
  projection map $\pi$. Then the uniformly quasiconformal
  isotopy between $\id$ and $\tilde{\phi}$ extends
  to a uniformly quasiconformal isotopy between their lifts under $\pi$, starting at the identity. The 
  isotopy extends to the boundary of $\tilde{\Sigma}^*$ and fixes it pointwise by~\cite{MS}*{Theorem~4.1}. 

 For every connected component $U$ of $V$, let $\psi_{U,t}$
 be the lifted isotopy on $U$, starting at the identity. The lifts to
 the universal covering discs fix the boundary circle pointwise. They
 share the dilatation bound of the target isotopy, since the covering
 maps are holomorphic. By \cite{EarleMcMullen}*{Proposition~2.3(a)},
 they move points by a bounded hyperbolic distance, with a bound
 depending only on this common dilatation bound. The same bound holds
 downstairs in the hyperbolic metric of each $U$.

 To check continuity across the boundary, fix $b\in Y\setminus V$.
 We may remove three points of $Y\setminus V$ away from $b$
 to obtain a hyperbolic surface $X$ containing $V$ and $b$.
 Indeed, in this case $Y\setminus\Omega$ is not totally disconnected,
 so there are enough such points. By Schwarz--Pick, the hyperbolic
 metric on every $U$ dominates that of $X\setminus\{b\}$. In a local
 coordinate centred at $b$, the latter metric has density bounded below
 by a positive constant times $1/(r\log(1/r))$, where $r$ is the distance
 to $0$ in this coordinate \cite{Epstein}*{Proposition~1, part~A, with $K=\{b\}$}.
 The radial integral diverges at $0$, so leaving any fixed small coordinate
 disc from a point tending to $b$ requires hyperbolic length tending
 to infinity, uniformly in $U$. The bounded-displacement estimate implies that
 $\psi_{U,t}(z)$ tends to $b$ whenever $z$ tends to $b$, uniformly in
 $t$ and $U$.

 We can therefore combine the maps $\psi_{U,t}$ on the components
 of $V$, using the identity on $Y\setminus V$, to obtain a jointly
 continuous isotopy on $Y$. Each map is a homeomorphism, as it is a
 continuous bijection of $Y$ onto itself. Royden's glueing lemma
 \cite{RempeRigidity}*{Proposition~2.10} gives quasiconformality of the
 extension. Taking $t=1$ gives the required $\tilde{\psi}$.
\end{proof}

\subsection{The pull-back map}
From now on we will assume that $g>0$ or $\# A>3$. The mechanism 
 underlying the proof of Theorem~\ref{thm:mainmarked} is the one
 that was introduced by Thurston. Given any complex structure on 
 $\Sigma$, we may pull back this structure to $\Omega$, and extend
 by the existing structure outside $\Omega$. This gives us another 
 conformal structure on $\Sigma$; our map is holomorphic 
 as a function between these two structures. When the two
 structures agree up to isotopy relative to $A$, we 
 obtain the holomorphic realisation
we are looking for. The space of complex structures
up to isotopy is called \emph{Teichm\"uller space}; for our case
of finitely punctured compact surfaces, Teichm\"uller space is a finite-dimensional
complex manifold. 

Lemma~\ref{lem:lifts} 
implies that the pull-back construction we just described in fact
defines a self-map of Teichm\"uller space, called 
the \emph{Thurston pull-back map} $\sigma=\sigma_f$. The goal of the
remainder of the section is to define this map more precisely and
to establish its key properties:
\begin{enumerate}[(1)]
\item The Thurston pull-back map $\sigma_f$ is a 
  holomorphic self-map of Teichm\"uller space. (See~Proposition~\ref{prop:pullback-properties}.)
\item The map $\sigma_f$ is strictly contracting on Teichm\"uller space.
   (Lemma~\ref{lem:strict-pullback}.)\label{item:contraction}
\item The function $f$ is realised if and only if $\sigma_f$ has a fixed point.
  In this case, the fixed point is unique and
   $\sigma_f^n(\tau)$ converges to this fixed point for every point
   $\tau$ of Teichm\"uller space. (Propositions~\ref{prop:realisation-fixed-point} and~\ref{prop:pullback-convergence}).
\item If $f$ is not realised, every orbit of $\sigma_f$ is unbounded. (Proposition~\ref{prop:pullback-convergence})
\end{enumerate}
We follow the framework outlined in~\cite{Prochorov}*{\S6.4};
compare also \cite{Prochorov}*{\S2.2.3} for maps of the sphere.

A \emph{marked Riemann surface} is a pair $(X,\phi)$, where $X$ is a
compact Riemann surface and $\phi\colon\Sigma\to X$ is a
quasiconformal homeomorphism. The homeomorphism
$\phi$ is called the \emph{marking}; the marked points on $X$ are
the points of $\phi(A)$.
Two pairs $(X,\phi)$ and $(\tilde{X},\tilde{\phi})$ are \emph{equivalent} if there is a
conformal isomorphism $a\colon X\to \tilde{X}$ such that $a\circ\phi$ and
$\tilde{\phi}$ are isotopic relative to $A$.
The \emph{Teichm\"uller space} $\Teich(\Sigma,A)$ consists of these
equivalence classes. We distinguish the surface $X$, its marked
representative $(X,\phi)$ and the point $\tau=[(X,\phi)]$.
We may equivalently express Teichm\"uller equivalence
between $(X,\phi)$ and $(\tilde{X},\tilde{\phi})$ as a relation between the complex dilatations
$\mu(\phi)$ and $\mu(\tilde{\phi})$ of their markings, also called their 
\emph{Beltrami differentials}. Through this equivalence, $\Teich(\Sigma,A)$ 
inherits the structure of a complex manifold \cite{HubbardTeich1}*{Theorem~6.5.1}.

For
$\tau=[(X,\phi)]$ and $\tilde{\tau}=[(\tilde{X},\tilde{\phi})]$, the \emph{Teichm\"uller distance} is
\[
 d(\tau,\tilde{\tau})\defeq\frac12\inf_u\log K(u),
\]
where $u\colon X\to \tilde{X}$ ranges over
quasiconformal homeomorphisms such that $u\circ\phi$ is isotopic
to $\tilde{\phi}$ relative to $A$, and $K(u)$ is the maximal quasiconformal
dilatation of $u$. 
%When the marking is understood, and there is no
%possibility of confusion, we also write $X$
%for the pair $(X,\phi)$ and for its class $\tau=[(X,\phi)]$. 
% Thus $d(\tau,\tilde{X})$
% and $\sigma X$ refer to Teichm\"uller points, whereas curves and
% differentials on $X$ are considered on the underlying Riemann surface.
For background on Teichm\"uller space, see \cite{HubbardTeich1}*{Chapter~6}.

Given $(X,\phi)$, pull the complex structure of $X$ back to $\Omega$ by
$\phi\circ f$. On $\Sigma\setminus\Omega$, keep the original
complex structure of $\Sigma$. Since $f$ and $\phi$ have bounded
dilatation, this gives a bounded measurable complex structure on
$\Sigma$. The measurable Riemann mapping theorem supplies a compact
Riemann surface $Y$ and a quasiconformal homeomorphism
$\psi\colon\Sigma\to Y$ integrating this structure. The map
\[
 h\defeq\phi\circ f\circ\psi^{-1}\colon\psi(\Omega)\to X
\]
is holomorphic, and the complex dilatation of $\psi$ vanishes almost
everywhere on $\Sigma\setminus\Omega$. The \emph{Thurston pull-back map}
is defined by
\begin{equation}\label{eq:pullback-definition}
 \sigma\defeq \sigma_f\colon\Teich(\Sigma,A)\to\Teich(\Sigma,A);\quad
  [(X,\phi)] \mapsto [(Y,\psi)].
\end{equation}

\begin{proposition}[Properties of $\sigma$]\label{prop:pullback-properties}
The map $\sigma$ in~\eqref{eq:pullback-definition} is well defined,
holomorphic and nonexpanding for the Teichm\"uller distance:
\[
 d(\sigma\tau,\sigma\tilde{\tau})\le d(\tau,\tilde{\tau})
 \qquad\text{for all }\tau,\tilde{\tau}\in\Teich(\Sigma,A).
\]
\end{proposition}

\begin{proof}
That $\sigma$ is well-defined follows from Lemma~\ref{lem:lifts}.
 Indeed, suppose that $(\tilde{X},\tilde{\phi})\in [(X,\phi)]$, and let  
  $\tilde{\psi}\colon \Sigma\to\tilde{Y}$ and
 $\tilde{h}\colon \tilde{\psi}(\Omega)\to\tilde{X}$ be the corresponding quasiconformal
 homeomorphism and holomorphic function 
 from the definition of the Thurston pull-back. We must show that
 $[(Y,\psi)] = [(\tilde{Y},\tilde{\psi})]$. 
 
 Choose
a conformal isomorphism $a\colon \tilde{X}\to X$ such that $a\circ\tilde{\phi}$ is 
isotopic to $\phi$ relative to $A$. Apply Lemma~\ref{lem:lifts} to
 $f$ and $h$. It follows that there is a 
quasiconformal homeomorphism $\beta\colon \Sigma\to Y$ isotopic to
$\psi$ with $h\circ \beta = a\circ \tilde{\phi}\circ f$ on $\Omega$ and $\beta = \psi$
outside $\Omega$. The isotopy is relative to $f^{-1}(A)\cup(\Sigma\setminus \Omega)\supset A$;
in particular, the two maps are isotopic relative to $A$. 

Since $a$ is conformal, the map $\beta$ satisfies the same Beltrami equation as
$\tilde{\psi}$, so there is a conformal isomorphism $b\colon \tilde{Y}\to Y$
with $b\circ\tilde{\psi}=\beta$. As $\beta$ is isotopic to $\psi$, indeed 
$[(Y,\psi)]=[(\tilde{Y},\tilde{\psi})]$, as required. 

For holomorphicity, represent a varying complex structure by the
complex dilatation of its marking. The composition formula for complex dilatations shows
that its pull-back by the fixed quasiregular map $f$ depends
holomorphically on this coefficient. On $\Sigma\setminus\Omega$
the coefficient is fixed at zero. Using local holomorphic sections
of the projection to Teichm\"uller space now gives holomorphicity
of $\sigma$ \cite{HubbardTeich1}*{Theorem~6.5.1}.

Finally, let $\tau=[(X,\phi)]$ and $\tilde{\tau}= [(\tilde{X},\tilde{\phi})]$
be points in Teichm\"uller space, and let $u\colon X\to \tilde{X}$ be a quasiconformal map compatible
with the markings, so that $u\circ\phi$ is isotopic to $\tilde{\phi}$ relative
to $A$. Write $W=\psi(\Omega)$. Lemma~\ref{lem:lifts}, applied
to the equivalence given by $\tilde{\phi}\circ\phi^{-1}$ and
$\tilde{\psi}\circ\psi^{-1}$, gives a compatible map
$v\colon Y\to \tilde{Y}$ with $\tilde{h}\circ v=u\circ h$ on $W$.
There its dilatation is at most $K(u)$, while its complex dilatation
vanishes almost everywhere on $Y\setminus W$, where it agrees with $\tilde{\psi}\circ\psi^{-1}$.
Taking the infimum over $u$ gives
\[
 d(\sigma\tau,\sigma\tilde{\tau})\le d(\tau,\tilde{\tau}).\qedhere
\]
\end{proof}

\subsection{Realisations and fixed points}
 The definition of the pull-back map was made with the intent that
 its fixed points should correspond to realisations of $f$. 
 We now prove that that is indeed the case. 

\begin{proposition}\label{prop:realisation-fixed-point}
The map $f$ has a holomorphic realisation relative to $A$ if and only
if $\sigma$ has a fixed point.
\end{proposition}

\begin{proof}
Suppose $\tau=[(X,\phi)]$ is fixed, and let $(Y,\psi)$ and $h$ be
as in the construction of $\sigma$. There is a conformal isomorphism
$a\colon Y\to X$ such that $a\circ\psi$ is isotopic to $\phi$
relative to $A$. Set
\[
 W\defeq a(\psi(\Omega)),\qquad
 \widetilde h\defeq h\circ a^{-1}\colon W\to X.
\]
Then $\phi\circ f=\widetilde h\circ(a\circ\psi)$ on $\Omega$.
The source marking $a\circ\psi$ has zero complex dilatation almost
everywhere on $\Sigma\setminus\Omega$ and is isotopic to $\phi$
relative to $A$. Thus $\widetilde h$, with markings $\phi$ and
$a\circ\psi$, is a realisation relative to $A$.

Conversely, let $h\colon W\to X$, with markings $\phi,\psi$, be
such a realisation. The identity $\phi\circ f=h\circ\psi$ says
that $\psi$ integrates the pulled-back structure on $\Omega$.
Its complex dilatation is zero almost everywhere on the complement,
so $\sigma[(X,\phi)]=[(X,\psi)]$. The two markings are isotopic
relative to $A$; hence these classes agree, and $[(X,\phi)]$
is fixed.
\end{proof}

\subsection{Uniqueness and convergence}
Let $\tau=[(X,\phi)]\in\Teich(\Sigma,A)$, and let $h\colon W\to X$ be a holomorphic map obtained in the
pull-back construction, with $W\subset Y$. Put $B=\phi(A)$.
For each connected component $U$ of $W$, the restriction
\[
 h\colon U\setminus h^{-1}(B)\to X\setminus B
\]
is a covering of infinite degree: every point of $X\setminus B$
has infinitely many preimages in $U$.
This follows from the islands property for finite-type maps
\cite{Epstein}*{Proposition~9, p.~88}, applied separately on each
domain component; removing the discrete set $h^{-1}(B)\cap U$
does not disconnect $U$.
We shall see that this infinite degree forces the norm of the
derivative of $\sigma$ to be less than one at every point, strengthening
the nonexpansion in Proposition~\ref{prop:pullback-properties}
and establishing~\ref{item:contraction} above.

We recall the quadratic-differential description of this derivative.
At $\tau=[(X,\phi)]$, the cotangent space is the finite-dimensional
space $Q(X,B)$ of integrable holomorphic quadratic differentials
on $X\setminus B$, or equivalently meromorphic quadratic
differentials on $X$ with at most simple poles in $B$.
See \cite{HubbardTeich1}*{Proposition~6.6.2 and Corollary~6.6.4} and
\cite{McMullenEntropy}*{\S4, p.~958}.
The dual Teichm\"uller norm is the $L^1$-norm
\[
 \|q\|_1\defeq\int_X|q|,\qquad
 |q|=|a(z)|\,\dif x\,\dif y
 \quad\text{when }q=a(z)\,\dif z^2.
\]
For the map $h\colon W\subset Y\to X$, the dual of
$D_\tau\sigma$ is the pushforward
\[
 h_*\colon Q(Y,\psi(A))\longrightarrow Q(X,B),\qquad
 h_*\eta=\sum_\kappa\kappa^*\eta,
\]
where, on a disc in $X\setminus B$, the sum is over all inverse
branches $\kappa$ of $h$. For the pushforward and its integrability,
see \cite{AstorgFinite}*{\S2}; for its interpretation as the dual
derivative in the sphere case, see
\cite{Astorg}*{Chapter~1, Lemma~3.3} and
\cite{Prochorov}*{Proposition~2.2.19}.
The same change-of-variables argument applies here: an infinitesimal
change of complex structure is described by a Beltrami differential,
which pulls back by $h$ on $W$ and is zero off $W$.
Its pairing with $\eta$ is therefore the pairing of the original
variation with the inverse-branch sum above.
The triangle inequality gives
$\|h_*\eta\|_1\le\int_W|\eta|\le\|\eta\|_1$.
In particular, the sum is integrable and extends across $B$ with
at most simple poles.

\begin{lemma}\label{lem:strict-pullback}
The map $\sigma$ strictly decreases the distance between any two
distinct Teichm\"uller points.
\end{lemma}

\begin{proof}
Let $\eta\ne0$ belong to $Q(Y,\psi(A))$.
Suppose equality holds in
\[
 \|h_*\eta\|_1\le\int_W|\eta|\le\|\eta\|_1,
\]
and set $Q=h_*\eta$, so $Q\ne0$.
On a disc in $X\setminus B$ avoiding the zeros of $Q$, equality
in the triangle inequality says that each quotient
$\kappa^*\eta/Q$ is nonnegative real almost everywhere.
Being holomorphic, it is constant. Analytic continuation gives
\[
 \eta=c_C\,h^*Q
 \quad\text{on each connected component }C
 \text{ of }W\setminus h^{-1}(B),
\]
where $c_C>0$ may depend on $C$.
Positivity uses connectedness of the compact surface $Y$:
a nonzero holomorphic differential on $Y\setminus\psi(A)$ cannot
vanish on an open subset. 

Fix one such component $C$ and a disc $D\subset X\setminus B$
avoiding the zeros of $Q$. Infinitely many components of
$h^{-1}(D)\cap C$ map conformally onto $D$. Each contributes
the same positive quantity $c_C\int_D|Q|$ to $\int_C|\eta|$,
contradicting integrability.
Thus the $L^1$ norm decreases strictly for every nonzero
cotangent vector. Compactness of the unit sphere in this
finite-dimensional space gives $\|D_\tau\sigma\|<1$.
Integrating along a Teichm\"uller geodesic segment proves the
assertion.
\end{proof}

\begin{proposition}[Fixed points and convergence]\label{prop:pullback-convergence}
The pull-back map has a fixed point if and only if one of its orbits
is bounded. If a fixed point exists, it is unique and every orbit
converges to it.
\end{proposition}

\begin{proof}
First, any nonempty compact set $K\subset \Teich(\Sigma,A)$ with $\sigma(K)=K$ consists
of a single fixed point. Indeed, if its diameter were positive,
choose $x,y\in K$ whose images realise that diameter. Then
\[
 \operatorname{diam}K
   =d(\sigma x,\sigma y)<d(x,y)\le\operatorname{diam}K,
\]
a contradiction.

Now suppose an orbit is bounded. Closed balls in finite-dimensional
Teichm\"uller space are compact \cite{HubbardTeich1}*{Proposition~6.4.4 and Chapter~7}, so its set $K$ of accumulation
points is nonempty and compact. Continuity gives $\sigma(K)\subset K$.
Conversely, taking a convergent subsequence of the predecessors of
any subsequence converging to a point of $K$ gives $K\subset\sigma(K)$.
Thus $K$ consists of a single fixed point, and the orbit converges to it.
This proves the ``if'' direction of the first statement.

Now suppose that a fixed point exists. There cannot be two distinct
fixed points, by applying the first paragraph to the set consisting
of those two points. Finally, nonexpansion implies that every orbit
stays within its initial distance of the fixed point. So every orbit is
bounded, and the preceding argument gives its convergence.
\end{proof}

The existence problem has now been reduced to boundedness of a
pull-back orbit. We finish by translating uniqueness of the fixed
point into uniqueness of the holomorphic realisation.

\begin{corollary}[Uniqueness of the realisation]\label{cor:unique-realisation}
If $f$ is realised relative to $A$, its holomorphic realisation is
unique up to conformal conjugacy.
\end{corollary}

\begin{proof}
Let $h_i\colon W_i\to X_i$, with markings $\phi_i,\psi_i$ for
$i=1,2$, be two realisations. As we have already seen, 
each $(X_i,\phi_i)$ represents a fixed point of $\sigma$, so by
uniqueness, $[(X_1,\phi_1)]=[(X_2,\phi_2)]$.
Choose a conformal isomorphism $a\colon X_1\to X_2$ such that
$a\circ\phi_1$ is isotopic to $\phi_2$ relative to $A$. As in the proof of
Proposition~\ref{prop:pullback-properties}, we apply Lemma~\ref{lem:lifts}
to obtain a conformal isomorphism $b\colon X_1\to X_2$ 
such that
\[
 b(W_1)=W_2,\qquad h_2\circ b=a\circ h_1\quad\text{on }W_1,
\]
and such that $a^{-1}\circ b$ is isotopic to the
identity relative to $B\defeq \psi_1(A)$. Since $X_1\setminus B$ is hyperbolic,
this automorphism is the identity \cite{HubbardTeich1}*{Proposition~6.4.9}. Thus $b=a$, and $a$ is the
required conjugacy. For the sphere case, compare
\cite{Prochorov}*{Proposition~2.2.22}.
\end{proof}

\section{The idea of the proof}\label{sec:idea}

We saw in Proposition~\ref{prop:realisation-fixed-point} that 
a holomorphic realisation of $f$ exists if and
only if the Thurston pull-back map $\sigma$ has a fixed point. In that case
every pull-back orbit converges to this fixed point; otherwise,
 every orbit is unbounded
(Proposition~\ref{prop:pullback-convergence}). 

We must thus show that the existence of unbounded orbits under
$\sigma$ is equivalent to the existence of a Thurston obstruction. 
The goal of this section is to explain and motivate the 
overall outline of the proof. We begin by reviewing why the 
existence of a Thurston obstruction prevents
convergence to a fixed point. This will naturally lead to one
of the central ideas of our proof: the notion of \emph{generalised
Thurston obstructions}.

\subsection*{A Thurston obstruction prevents realisation}
Let $\Gamma$ be a stable multicurve, with transition matrix $T$.
Choose a representative $(X,\phi)$ of a point $\tau\in\Teich(\Sigma,A)$.
Suppose that $X\setminus\phi(A)$ contains disjoint annuli whose core curves
represent the curves of $\Gamma$ under $\phi$, and let $m=(m_\gamma)_{\gamma\in\Gamma}$ be a vector recording their moduli. 
Suppose that 
$\gamma$ has a preimage component homotopic to some $\alpha\in \Gamma$,
which is mapped with degree $d$ by $f$. Then the annulus 
modulus $m_\gamma$ lifts to an annulus of modulus $m_\gamma/d$ 
in the homotopy class of $\alpha$. 
Several such lifts may be homotopic to the same curve $\alpha$
of $\Gamma$. They are contained in a joint annulus, whose modulus
is bounded below by the sum of the moduli of the individual annuli, 
by the Gr\"otzsch inequality. This sum is exactly the entry
for $\alpha$ in the vector 
$T\cdot m$. Hence this vector gives lower bounds for the
annulus moduli after one pull-back.

More generally, write $\Mod_\tau(\alpha)$ for the supremum of the moduli
of embedded annuli in $X\setminus\phi(A)$ whose core curves represent
$\phi(\alpha)$. This depends only on $\tau$, not on the chosen representative $(X,\phi)$.
Applying the same argument to the lifts under $k$ iterates gives
\begin{equation}\label{eq:annulus-iteration}
             \Mod_{\sigma^k\tau}(\alpha)\ge (T^km)_\alpha .
\end{equation}
%The details about lifts and the addition of moduli are recalled in
%Section~\ref{sec:modulus}. 
In particular, suppose that $v\geq 0$ is a nonzero eigenvector of $T$
 with eigenvalue $\lambda \geq 1$. Start Thurston iteration
 at a point $\tau_M$ of Teichm\"uller space represented by a surface
 with disjoint annuli of moduli $m_\alpha\ge M v_\alpha$ in the classes
 of $\Gamma$. By \eqref{eq:annulus-iteration},

 \[ \Mod_{\sigma^n(\tau_M)}(\alpha) \geq M\cdot (T^n\cdot v)_{\alpha}
     \geq M\cdot \lambda^n \cdot v_{\alpha} \geq M\cdot v_{\alpha}.\] 

It is well-known that we can choose $M$ as large as we wish by choosing the initial
complex structure appropriately. Indeed,
it is well-known that we can choose a complex structure in which
the closed hyperbolic geodesics representing
the curves of $\Gamma$ have very short hyperbolic length. Then
each is contained in an annulus of large modulus. 
(See below for a specific construction that achieves this.)

If $\sigma$ had a fixed point $\tau_*$, we would have 
 $\Mod_{\sigma^n(\tau)}(\alpha)\to \Mod_{\tau_*}(\alpha)$
 as $n\to\infty$ for all $\tau\in \Teich(\Sigma,A)$.
 For a class with $v_\alpha>0$, this contradicts the lower bound
 above when $M v_\alpha>\Mod_{\tau_*}(\alpha)$.
 So we have shown the ``easy'' direction of Theorem~\ref{thm:mainmarked}:
 
\begin{proposition}\label{prop:obstruction-nonrealisation}
If $f$ has a Thurston obstruction relative to $A$, it has no
holomorphic realisation.
\end{proposition}
% \begin{proof}
% Let $T$ be the transition matrix of the obstruction, and choose a
% nonzero nonnegative vector $v$ with $Tv=\rho(T)v$. Suppose that a
% realisation exists, and let $\tau_*$ be the corresponding fixed point of
% $\sigma$. Choose $\alpha$ with $v_\alpha>0$ and then choose $M$ so that
% $Mv_\alpha>\Mod_{\tau_*}(\alpha)$. There is a point $\tau=[(X,\phi)]$ whose representative contains
% disjoint annuli about $\phi(\Gamma)$ with moduli $m\ge Mv$: one obtains
% such a surface by inserting sufficiently long cylinders along the
% curves. Since $\rho(T)\ge1$, \eqref{eq:annulus-iteration} gives
% \[
%        \Mod_{\sigma^k\tau}(\alpha)\ge M\rho(T)^k v_\alpha
%           \ge Mv_\alpha>\Mod_{\tau_*}(\alpha)\qquad(k\ge0).
% \]
% This contradicts convergence of $\sigma^k\tau$ to $\tau_*$. Here we use
% continuity of $\Mod_\tau(\alpha)$ in $\tau$, which follows from
% quasiconformal distortion of annulus modulus.
% \end{proof}

\subsection*{From weighted curves to measured foliations}
There is a particularly nice way of letting the moduli
around $\Gamma$ tend to infinity.
Give the curves of $\Gamma$ nonnegative weights, omitting any curve
whose weight is zero, and represent them by cylinders foliated by
parallel closed curves. The weight is the transverse width of the
cylinder. Draw one cylinder as a rectangle of width $w$ and height
$\ell$, with its top and bottom edges identified. Its closed curves
run vertically, and its modulus is $w/\ell$. Stretching the width by
$e^t$ and shrinking the circumference by $e^{-t}$ multiplies this
modulus by $e^{2t}$. For a weighted multicurve these deformations fit
together to give a Teichm\"uller geodesic ray. The description by
quadratic differentials below makes this precise.

Measured foliations extend this picture beyond cylinders. Away from
finitely many singularities, a \emph{measured foliation} is locally a
family of parallel curves, called leaves, together with a measure on
arcs crossing them. The measure is unchanged when a transverse arc is
slid along the leaves. A weighted multicurve is represented by
cylinders of closed leaves with the prescribed transverse widths;
more general foliations may have regions with no closed leaves.
We work with their equivalence classes, recalled in
Section~\ref{sec:modulus}. For background, see
\cite{HM}*{Chapter~I, \S1} and \cite{FLP}.

Let $G$ be a nonzero measured foliation on $\Sigma\setminus A$.
Choose a representative $(X_0,\chi_0)$ of $\tau_0\in\Teich(\Sigma,A)$.
By the Hubbard--Masur theorem, the vertical foliation of a unique
integrable holomorphic quadratic differential $q$ on $X_0$ represents
$\chi_0(G)$. We recall the
precise correspondence in Section~\ref{sec:modulus}.
Rescale $G$ so that the flat area $\|q\|_1$ of $q$ is one. In a coordinate $z=x+iy$ with
$q=\dif z^2$, the vertical leaves have $x$ constant and the horizontal
leaves have $y$ constant. The deformation
\[
                       x+iy\longmapsto e^t x+i e^{-t}y
\]
defines the Teichm\"uller ray $\tau_t=[(X_t,\chi_t)]$ just described,
where $\chi_t$ is the deformed marking. Write $\Ext_\tau(G)$ for the
extremal length of $G$, equal to the area of the quadratic differential
representing $G$ on a representative of $\tau$. We use
$N_\tau(G)=\sqrt{\Ext_\tau(G)}$ when comparing lengths and intersection
numbers. The unit-area differential $q_t$ on $X_t$ has vertical
foliation $e^tG$, so $e^{-2t}q_t$ represents the original $G$. Consequently
\begin{equation}\label{eq:initial-ray-mod}
                         N_{\tau_t}(G)=e^{-t}.
\end{equation}

The annulus calculation above has the following counterpart for
the extremal length of a weighted multicurve. The square roots in the
weights reflect the quadratic dependence of extremal length on
transverse measure.
\begin{proposition}\label{prop:ordinary-ray}
Let $T$ be the transition matrix of a stable multicurve, and let
$v\ge0$, $v\ne0$, satisfy $Tv=\lambda v$, where $\lambda=\rho(T)>0$.
We call such a $v$ a Perron vector.
Give each curve $\alpha$ the weight $\sqrt{v_\alpha}$, omitting
zero weights, and write $G$ for the resulting weighted multicurve.
If $s$ is the number of positive weights, then
\[
             N_{\sigma^k\tau}(G)\le
             s\lambda^{-k/2}N_\tau(G)\qquad(k\ge0)
\]
at every point $\tau\in\Teich(\Sigma,A)$.
\end{proposition}
The proof is given in Section~\ref{sec:ray}. If $\lambda\ge1$, it
bounds $N_{\sigma^k\tau_t}(G)$ by a constant times $e^{-t}$,
uniformly in both $k$ and $t$.

\subsection{Generalised Thurston obstructions}
This last property makes sense for any measured foliation.
\begin{definition}\label{def:generalised}
A nonzero measured foliation $G$ is a \emph{generalised Thurston
obstruction} if, for some base point $\tau_0$ and after the unit-area
normalisation above, there exists $c>0$ such that
\begin{equation}\label{eq:ray-bound}
             N_{\sigma^k\tau_t}(G)\le c^{-1/2}e^{-t}
                         \qquad(t\ge0,\ k\ge0).
\end{equation}
\end{definition}
The same $c$ must work for every point on the ray and every number of
pull-backs. This condition prevents realisation for exactly the
reason used above. If a fixed point $\tau_*$ existed, letting $k\to\infty$
for a fixed $t$ would give $N_{\tau_*}(G)\le c^{-1/2}e^{-t}$.
Letting $t\to\infty$ contradicts $N_{\tau_*}(G)>0$.

The first step in the converse is that such a foliation always
exists when there is no fixed point.
\begin{proposition}\label{prop:ray-dichotomy}
For the pull-back map in the connected marked setting of
Section~\ref{sec:iteration}, with $\Omega\subsetneq\Sigma$, exactly
one of the following occurs: the pull-back map has a unique fixed point
and every orbit converges to it, or the pull-back admits a
generalised Thurston obstruction.
\end{proposition}
This follows from van Strien's theorem
\cite{vanStrien}*{Theorem~2.1}, which gives a stronger extremal length estimate
valid at every starting point of Teichm\"uller space. We give a simpler proof of the
estimate needed here in Section~\ref{sec:ray}. Starting with an
unbounded orbit, take geodesic segments from a base point to orbit
points farther away than all their predecessors. A limit of their
initial directions gives the required ray. The proof uses that the pull-back map is nonexpanding, together with
the extremal length formulas recalled in Section~\ref{sec:modulus}.

It remains to recover an ordinary obstruction from the foliation.
There are two cases, according to whether $G$ has cylinders of
closed leaves.

\subsection{Cylinders give a Thurston obstruction}
\begin{theorem}\label{thm:cylinder-obstruction}
If a generalised Thurston obstruction $G$ has a cylinder of closed
leaves, its cylinder core curves and all their essential closed preimages
form a stable multicurve whose transition matrix has spectral
radius at least one.
\end{theorem}
In particular, a generalised obstruction consisting of a weighted
multicurve yields an ordinary Thurston obstruction. The stable
multicurve includes the essential closed preimages of its core curves.

The proof in Section~\ref{sec:cylinders} identifies which annuli can
have modulus comparable to $e^{2t}$ on the pulled-back surfaces.
Finite lifts of the original cylinders provide such annuli. There
are also annuli passing through the unmarked preimages of $A$ that
we fill in when forming the pull-back. An upper bound for their
moduli shows that, at this scale, only the lifted cylinders
contribute. Their contributions add according to the transition
matrix. Condition~\eqref{eq:ray-bound} prevents these sums from
tending to zero as the number of pull-backs grows, and therefore
the spectral radius is at least one.

\subsection{Without cylinders, we find a Levy cycle}
\begin{theorem}\label{thm:levy}
If a generalised Thurston obstruction has no cylinder of closed
leaves of positive transverse weight, then $f$ has a Levy cycle
relative to $A$.
\end{theorem}
Here the curves are not visible as cylinders of $G$ itself. We find
them instead at the boundaries of limiting pieces of the surface
as it degenerates along the ray. The argument occupies
Sections~\ref{sec:area}--\ref{sec:exit}; its main steps are as follows.

\paragraph{Convergence of area measures.}
Fix a number $k$ of pull-backs. For $0\le j\le k$, choose representatives
$(Y_{j,t},\psi_{j,t})$ of $\tau_{j,t}\defeq\sigma^j\tau_t$.
On the deepest surface $Y_{k,t}$, represent $G$ by
a quadratic differential. After rescaling by $e^{2t}$, its area
measure converges in the original marking, and its direction
approaches the lifted direction of $q_t$ wherever area persists.
Push this differential forward through the intermediate levels.
The alignment of directions means that the loss of rescaled norm
through cancellation tends to zero. This gives the differentials
used to study the limiting coverings (Section~\ref{sec:area}).

\paragraph{Area on a limiting component.}
Some positive amount of area must survive away from the long annuli
that separate the surface into pieces. We call these complementary
pieces the thick components. Otherwise almost all the area would
remain in long flat cylinders, which is incompatible with the
absence of closed-leaf cylinders in $G$
(Proposition~\ref{prop:thick-mass}). On a thick component we can
therefore pass to a limit of both the maps and the differentials.
The decomposition into thin annuli and thick components, and the
analysis of limiting quadratic differentials, follow the approach
of Hubbard, Schleicher and Shishikura
\cite{HSS}*{\S\S4--5}. In their application the surfaces lie on a
pull-back orbit. Here they tend to infinity along an auxiliary
Teichm\"uller ray, as in van Strien's approach
\cite{vanStrien}*{\S10.2}.

\paragraph{Finite-degree limits.}
On a connected limiting covering, equality of the directions
becomes exact: the limiting source differential is a positive
constant times the pull-back of the target differential. If this
covering had infinite degree, every sheet above a small regular
disc would carry the same positive area, contradicting
integrability. This is the same argument used for strict
contraction in Section~\ref{sec:iteration}. The remaining limiting
coverings have finite degree and preserve the norm of the
differential. An essential boundary curve must occur among these
limiting components. Otherwise, continuation around all loops in
the regular target would preserve a finite set of sheets,
contradicting the infinite degree of the original connected covering.

\paragraph{A chain of degree-one lifts.}
Follow such a boundary curve through the intermediate pull-backs.
If a boundary circle covers the preceding one with degree $d$,
and the differential has orders $m_{\rm source}$ and $m_{\rm target}$
at the corresponding filled punctures, then
$m_{\rm source}+2=d(m_{\rm target}+2)$. These orders are bounded
in terms of the topology. Hence the product of the degrees is bounded
independently of $k$, and a sufficiently long chain contains a long
run of degree-one lifts.

To obtain a Levy cycle we also need to compare the curve classes
at different levels. The foliation gives this comparison:
the relevant curves become short in the same flat metric on
$X_t$. A fixed annulus about a limiting boundary has positive
crossing width, so these short curves cannot cross it. Lifting
disjoint representatives then shows that the selected classes have
pairwise disjoint representatives on the marked surface
(Section~\ref{sec:component}). There are only finitely many distinct
disjoint essential curve classes. A sufficiently long run therefore
contains a repeated class, and a shortest segment between repetitions
gives the required Levy cycle.

\section{Extremal length and measured foliations}\label{sec:modulus}

We recall the annulus modulus estimates, then introduce intersection numbers and extremal length for measured
foliations. We finish with the estimates along a Teichm\"uller ray.

Write $p\defeq\#A$ and $r\defeq3g-3+p$. If $r=0$, the marked
surface is a three-pointed sphere: its Teichm\"uller space is a point
and there are no essential curves. This case was settled in
Section~\ref{sec:iteration}, so we assume $r>0$ for the arguments below.

\subsection*{Extremal length and intersection number}
Let $\tau=[(X,\phi)]\in\Teich(\Sigma,A)$. For an essential simple
closed curve class $\alpha$ on $\Sigma\setminus A$, write
$\Mod_\tau(\alpha)$ for the supremum of the conformal moduli of embedded
annuli in $X\setminus\phi(A)$ with core curve in the class $\phi(\alpha)$.
We use the marking to identify curve and foliation classes on a
representative with those on $\Sigma\setminus A$. We use the convention
that a Euclidean cylinder of circumference $\ell$ and height $w$
has modulus $w/\ell$.

We will repeatedly use the fact that the moduli of disjoint annuli
in the class $\alpha$ sum to at most $\Mod_\tau(\alpha)$. This is the Gr\"otzsch
inequality applied to the annulus between their outermost boundaries.
For infinitely many annuli, apply it to each finite subcollection
and take the supremum.

For the transition matrix, apply this inequality to the finite-degree
lifts of a single annulus about $\beta$. It bounds each entry of
\eqref{eq:matrix}. Isotopies relative to $A$ lift through the
covering away from the marked points, so the entries depend only on
the curve classes.

\begin{lemma}[Finite lifts of discs with at most one marked point]
\label{lem:finite-disc-lift}
Let the target marking of a finite-type map contain the singular values,
and suppose that each marked source point in the domain maps to a
marked target point. Then a finite-degree closed lift of a peripheral
or inessential circle bounds a disc with at most one marked source point.
\end{lemma}
\begin{proof}
Puncture the target disc at its only marked point, or
at an ordinary point if it contains no marked point. The finite
covering associated with the closed lift is a punctured disc in the
pulled-back structure, and the covering is a power map there.
Its univalent inclusion into the compact source extends over the
puncture (equivalently, the inclusion has finite area there).
The extended inclusion is locally one-to-one. A missing centre would
therefore be an isolated removable singularity of the original map.
Thus the punctured disc caps at an ordinary or branched preimage.
By forward invariance, every source marked point in this disc lies
over the marked centre, when there is one.
\end{proof}

A nonzero measured foliation $F$ assigns a transverse measure to
arcs crossing its leaves. We identify foliations under isotopy and
Whitehead equivalence: a leaf segment joining singularities, called
a saddle connection, may be collapsed or expanded.

Denote the intersection number by $i(F,H)$. When one argument is a
simple curve, this is the infimum of its transverse measure over
representatives of the curve class. Intersection extends continuously
and homogeneously in each variable to measured foliations.
For weighted multicurves, it is the sum of the geometric intersection
numbers of pairs of core curves, each multiplied by the two weights.

For a measured foliation $F$ on the reference surface and a representative
$(X,\phi)$ of $\tau$, let $q_{X,\phi}(F)$ be the unique integrable
holomorphic quadratic differential on $X$ whose vertical foliation
represents $F$ under $\phi$. Its existence and uniqueness are the
Hubbard--Masur theorem \cite{HM}; see also
\cite{AntonakoudisGeometry}*{Theorem~5.1 in the arXiv version} for the
punctured setting. Poles at the marked points are allowed and are at
most simple.

Away from its singularities, the differential has coordinates
$z=x+iy$ in which it is $\dif z^2$; the transition maps are
$z\mapsto\pm z+c$. Vertical leaves have $x$ constant and transverse
length element $|\dif x|$. The full flat length element is
$|\dif z|$, and the area measure of $q=a(z)\,\dif z^2$ is
$|q|=|a(z)|\,\dif x\,\dif y$. We write
$\|q\|_1\defeq\int_X |q|$. The extremal length and its square root are
\[
   \Ext_\tau(F)=\|q_{X,\phi}(F)\|_1,\qquad
   N_\tau(F)=\sqrt{\Ext_\tau(F)}.
\]
These quantities depend only on $\tau$. Set $N_\tau(0)=0$.
For a simple curve $\alpha$ regarded as a measured foliation of
weight one, $\Ext_\tau(\alpha)=1/\Mod_\tau(\alpha)$.
Scaling the transverse measure by $a>0$ scales $N_\tau(F)$ by $a$
and $\Ext_\tau(F)$ by $a^2$.

Extremal length has an area-minimising description. For each essential
simple curve class $\beta$ with $i(F,\beta)>0$, divide the length of
each curve in that class by $i(F,\beta)$. Then $\Ext_\tau(F)$ is the
least area of a conformal metric in which all these weighted lengths
are at least one. This is the modulus of the weighted curve family.
Indeed, on any annulus in class $\beta$ the
length--area inequality bounds the area below by its modulus times
$i(F,\beta)^2$. Taking the supremum over annuli and then over $\beta$
gives $\Ext_\tau(F)$ by the duality formula
\begin{equation}\label{eq:duality}
 \Ext_\tau(F)=\sup_\beta i(F,\beta)^2\Mod_\tau(\beta).
\end{equation}
The metric of $q_{X,\phi}(F)$ attains the bound: the flat length of
each curve is at least its transverse measure. The duality formula
follows from extremal length duality and density of projective simple
curves \cites{Kerckhoff,GardinerMasur}. For measured foliations
$F,H$ we shall also use Minsky's inequality
\cite{MinskyEnds}*{Lemma~5.1} (see \cite{MiyachiEL}*{\S2.3} for the finite-type formulation):
\begin{equation}\label{eq:intersection-modulus}
                  i(F,H)\leq N_\tau(F)N_\tau(H).
\end{equation}

The inequality is sharp for the horizontal foliation of the
quadratic differential representing $H$. After normalising that
horizontal foliation we obtain
\begin{equation}\label{eq:foliation-duality}
    N_\tau(H)=\max_{N_\tau(L)\le1}i(H,L).
\end{equation}

\subsection*{Extremal length along a Teichm\"uller ray}
Fix the number of pull-backs. For a ray normalised as in
\eqref{eq:initial-ray-mod}, put
\begin{equation}\label{eq:depth-modulus}
 L_k\defeq\inf_{t\ge0}\frac{\Ext_{\tau_t}(G)}{\Ext_{\sigma^k\tau_t}(G)}
       =\lim_{t\to\infty}\frac{e^{-2t}}{\Ext_{\sigma^k\tau_t}(G)}.
\end{equation}
To justify the equality with the limit, the distance between
$\sigma^k\tau_s$ and $\sigma^k\tau_t$ is at most $t-s$ for $s<t$.
The extremal length at $\sigma^k\tau_t$ is therefore at least
$e^{-2(t-s)}$ times its value at $\sigma^k\tau_s$, so the ratio in
\eqref{eq:depth-modulus} is nonincreasing. We shall compare these lower
bounds as $k$ grows, using $L_k\ge ca^k$ with $c,a>0$.

In this notation, Definition~\ref{def:generalised} is equivalent to
$\inf_{k\ge0}L_k>0$.

For the foliation of Proposition~\ref{prop:ordinary-ray}, the largest
$a>0$ for which $L_k\ge ca^k$ holds with some $c>0$ is precisely $\rho(T)$
(Corollary~\ref{cor:perron-rate}). The constant $c$ matters when the
growth rate is one: the sequences $1$ and $1/k$ both have $k$th roots
tending to one, but only the first is bounded away from zero.

\section{Obstructing multicurves and unbounded orbits}\label{sec:ray}

Let $d$ denote the Teichm\"uller distance. We first show how a Thurston
obstruction gives the extremal length estimate in Definition~\ref{def:generalised}.
We then obtain the same estimate from any unbounded pull-back orbit.

\begin{proof}[Proof of Proposition~\ref{prop:ordinary-ray}]
We first bound the annulus moduli in each curve class, then combine
these estimates for the weighted multicurve. Choose a nonzero
nonnegative vector \(v\) with \(Tv=\lambda v\). For each \(\alpha\) with \(v_\alpha>0\) put
\(w_\alpha\defeq\sqrt{v_\alpha}\), and set
\(G\defeq\sum_{\alpha\colon v_\alpha>0}w_\alpha\alpha\).
For a representative \((X,\phi)\) of \(\tau\), the differential
representing \(G\) on \(X\) has a cylinder of width \(w_\alpha\) in class \(\alpha\).
If its circumference is \(b_\alpha\), its area \(w_\alpha b_\alpha\)
is at most the total area \(\Ext_\tau(G)\). Its modulus is consequently
at least \(v_\alpha/\Ext_\tau(G)\).

An annulus of modulus \(m\) has modulus \(m/d_0\) on a closed lift
of degree \(d_0\). The moduli of disjoint annuli in one essential
isotopy class sum to at most the supremum of the moduli in that class:
enclose any finite family of parallel subannuli in an annulus of
the same class and apply the Gr\"otzsch inequality. Applying this
to the lifts of the cylinders after \(k\) pull-backs gives
\[
       \Mod_{\sigma^k\tau}(\alpha)\ge
       \frac{(T^k v)_\alpha}{\Ext_\tau(G)}
       =\frac{\lambda^k v_\alpha}{\Ext_\tau(G)}.
\]
Here one may take finite partial sums of the contributions from the
lifts. The product \(T^k\) counts successive lifts with their
reciprocal degrees.

We now combine the curve estimates. Intersection with a test foliation
is additive over the weighted curves of $G$. Taking the maximum in
\eqref{eq:foliation-duality} gives the following triangle inequality:
\[
    N_{\sigma^k\tau}(G)
      \le\sum_{\alpha\colon v_\alpha>0}w_\alpha N_{\sigma^k\tau}(\alpha)
      \le s\lambda^{-k/2}N_\tau(G).
\]
Here \(s\) is the number of positive entries of \(v\). This gives the proposition.
\end{proof}

\subsection{The choice of ray}
We next construct a generalised obstruction from an unbounded orbit.
The argument uses only the Teichm\"uller metric and measured
foliations, and applies in every genus. We use \eqref{eq:foliation-duality}
and Kerckhoff's distance formula \cite{Kerckhoff}*{Theorem~4}, in the
finite-type formulation of \cite{FarbMasurRays}*{Theorem~2.2 and the following remark}:
\begin{equation}\label{eq:distance-duality}
   e^{d(\tau,\widetilde\tau)}=\max_{N_\tau(L)\le1} N_{\widetilde\tau}(L).
\end{equation}
The unit ball of \(N_\tau\) is compact by the Hubbard--Masur
correspondence \cite{HM}.

\begin{lemma}\label{lem:ray}
Let \(\sigma\) be a nonexpanding self-map of the Teichmüller space of a
finite-type marked surface. If the orbit of \(\tau_0\) is unbounded, there
is a unit-area differential \(q\) on a representative of \(\tau_0\) whose vertical measured
foliation satisfies \eqref{eq:ray-bound}.
\end{lemma}
\begin{proof}
Write \(\zeta_n\defeq\sigma^n \tau_0\). First choose orbit points at increasing
record distances from the base point: take times \(n_j\) such that
\(R_j\defeq d(\tau_0,\zeta_{n_j})\to\infty\) and
\(d(\tau_0,\zeta_m)\le R_j\) for \(0\le m\le n_j\).
We use these orbit points to choose a limiting direction. The initial
unit-area differentials of the geodesic segments \([\tau_0,\zeta_{n_j}]\)
converge after passing to a subsequence. Denote their
vertical measured foliations by \(G_j\), the limiting differential by
\(q\), its vertical foliation by \(G\), and its ray by \(\tau_t\). Then
\(G_j\to G\), \(N_{\zeta_{n_j}}(G_j)=e^{-R_j}\), and points at any fixed
distance \(s\) on the segments converge to \(\tau_s\).

The main point is to make the bound independent of the number \(k\)
of pull-backs. Consider all measured foliations \(H\) for which
\(\sup_{s\ge0}e^sN_{\tau_s}(H)<\infty\). Thus the square root of extremal length decays exponentially,
with a bound that may depend on the foliation. We will obtain
a common bound after normalising by the value at the base point.

The intersection inequality at \(\tau_s\), followed by \(s\to\infty\),
shows that any two members have zero intersection. To add their
transverse measures, represent them by measured geodesic laminations
on a fixed hyperbolic surface. Their supports have no transverse
crossings, so the measures in any finite subcollection can be added.
Intersection with any other foliation is additive under this
operation \cite{FLP}.

The common bound will follow from finite dimensionality. The functions
\(i(H,\cdot)\) for this collection span a finite-dimensional real
vector space \(V\). Indeed, \(m\) independent such functions give a
continuous injection of the positive orthant of \(\mathbb R^m\) into
measured-foliation space by the addition just described.
Measured-foliation space is homeomorphic to \(\mathbb R^{6g-6+2\#A}\),
so invariance of dimension gives \(m\le6g-6+2\#A\). On \(V\) put
\[
              \|u\|_{\widetilde\tau}\defeq\max_{N_{\widetilde\tau}(L)\le1}|u(L)|.
\]
For \(u=i(H,\cdot)\) this is \(N_{\widetilde\tau}(H)\) by
\eqref{eq:foliation-duality}. Choose a basis from the given intersection
functions. For each basis vector \(u\), the quantities
\(e^s\|u\|_{\tau_s}\) are bounded. The coefficients of a vector in this
basis are bounded on the \(\|\cdot\|_{\tau_0}\)-unit ball. There is therefore
a constant \(B\) depending only on the ray such that
\begin{equation}\label{eq:ray-fd}
          N_{\tau_s}(H)\le B e^{-s}N_{\tau_0}(H) \qquad(s\ge0)
\end{equation}
for every member \(H\) of the collection.

We now apply this common bound to the pull-back. Fix \(t\) and \(k\).
For \(n_j\ge k\), choose a foliation realising the maximum in the
distance formula from \(\zeta_{n_j-k}\) to \(\tau_t\), scaled so that
\[
   N_{\zeta_{n_j-k}}(U_j)=e^{-R_j},\qquad
   N_{\tau_t}(U_j)=\exp\bigl(d(\tau_t,\zeta_{n_j-k})-R_j\bigr).
\]
The choice of record distances gives \(N_{\tau_0}(U_j)\le1\).
By compactness, pass to a subsequence with \(U_j\to U\).
We must check that this limit belongs to the collection just
considered. If \(\xi_{j,s}\) is the point at distance \(s\) on the
\(j\)-th segment, the triangle inequality and nonexpansion give
\[
   d(\xi_{j,s},\zeta_{n_j-k})
       \le R_j-s+k\,d(\tau_0,\sigma \tau_0).
\]
It follows that \(N_{\tau_s}(U)\le\exp(kd(\tau_0,\sigma \tau_0)-s)\) for every
\(s\ge0\). Thus \(U\) belongs to the collection. Applying \eqref{eq:ray-fd}
replaces the estimate depending on \(k\) by the uniform bound
\(N_{\tau_t}(U)\le Be^{-t}\). To transfer this bound to the limiting
foliation of the ray, use nonexpansion once more:
\[
 N_{\sigma^k \tau_t}(G_j)
 \le\exp\bigl(d(\sigma^k\tau_t,\zeta_{n_j})-R_j\bigr)
 \le\exp\bigl(d(\tau_t,\zeta_{n_j-k})-R_j\bigr)=N_{\tau_t}(U_j).
\]
Passing to the limit gives \(N_{\sigma^k \tau_t}(G)\le Be^{-t}\).
The initial choice of \(G\) and \(B\) was independent of \(t\) and
\(k\), which proves \eqref{eq:ray-bound} with \(c=B^{-2}\).
\end{proof}

\subsection{The fixed-point dichotomy}
We can now combine the choice of ray with the convergence result
from Section~\ref{sec:iteration}.

\begin{proof}[Proof of Proposition~\ref{prop:ray-dichotomy}]
By Proposition~\ref{prop:pullback-convergence}, either there is a unique
fixed point attracting every orbit, or every orbit is unbounded.
Write $\tau_*$ for the fixed point in the first case. If \eqref{eq:ray-bound} held,
continuity at this fixed point would give
\(N_{\tau_*}(G)\le c^{-1/2}e^{-t}\) by taking \(k\to\infty\) for each fixed
\(t\). This is impossible for large \(t\). Conversely, without a fixed
point every orbit is unbounded and Lemma~\ref{lem:ray} gives the
required foliation.
\end{proof}

In particular, a classical obstruction prevents convergence to a fixed
point, even if its Perron eigenvalue is exactly one. In the other direction,
the preceding argument supplies only a measured foliation and a Teichm\"uller ray \(\tau_t\). To find a multicurve for the original map we
must examine which annuli can have large modulus on these surfaces.

\section{Closed leaves and Thurston obstructions}\label{sec:cylinders}

Suppose that the vertical foliation $G$ of the unit-area differential $q$ on
$X_0$ has a cylinder of closed leaves. A cylinder is always taken in the complement of the
marked points $\chi_0(A)$. In particular, a regular marked point can lie on its
boundary. If a maximal cylinder of closed leaves of $G$ has width $w$ and circumference
$\ell$ in the $q$-metric, its core curve occurs in $G$ with weight $w$, and its
modulus is $w/\ell$. The deformation $x+iy\mapsto e^t x+i e^{-t}y$
multiplies this modulus by $e^{2t}$.

Our aim is to recover a Thurston obstruction from the cylinders.
We first determine which annuli can have large modulus after
pull-back. In measuring modulus we fill in the extra preimages of
$A$, so an annulus on the resulting surface may cross these filled
points instead of being a lift of an original cylinder.
The following proposition shows that only lifted cylinders
contribute at order $e^{2t}$. It applies to any Teichm\"uller ray.

\begin{proposition}\label{prop:cylinder-asymptotic}
Fix $k\geq 0$ and an essential simple closed curve $\alpha$.
Choose a representative $(Y,\psi)$ of $\tau_{k,0}\defeq\sigma^k\tau_0$.
On $Y$, let $\mathcal D_\alpha$ consist of the
finite-degree lifts $D$ of maximal cylinders of closed leaves of $G$ for which the
core curve of $D$ represents $\alpha$ under $\psi$. Then
\begin{equation}\label{eq:cylinder-asymptotic}
 \lim_{t\to\infty} e^{-2t}\Mod_{\sigma^k\tau_t}(\alpha)
 =\sum_{D\in\mathcal D_\alpha}\Mod(D).
\end{equation}
Here the modulus on the left is measured relative to $A$. On the right a
degree-$d$ lift of a cylinder of modulus $m$ contributes $m/d$.
\end{proposition}

\begin{proof}
Write $\tau_{k,t}\defeq\sigma^k\tau_t$, and let $(Y_t,\psi_t)$ be
representatives obtained by the pull-back construction, with
$(Y_0,\psi_0)=(Y,\psi)$. Throughout this proof $k$ is fixed.

\smallskip
\noindent\emph{Lower bound from the lifted cylinders.}
On $Y$ the annuli $D\in\mathcal D_\alpha$
are disjoint and parallel. The sum of the moduli of any finite collection
of them is at most $\Mod_{\tau_{k,0}}(\alpha)$, by the Gr\"otzsch inequality for annuli.
In particular the series in \eqref{eq:cylinder-asymptotic} has a finite
sum, which we denote by $b$. The same lifts on $Y_t$ have their moduli
multiplied by $e^{2t}$. This gives the required lower bound.

\smallskip
\noindent\emph{Upper bound by a length--area estimate.}
We construct a conformal metric on $Y_t$.
We want almost every parallel circle in any annulus of class $\alpha$
to have length at least $1-o(1)$, while keeping the area small.
This will bound annulus modulus by area: write an annulus of
modulus $m$ as
$(0,m)\times(\mathbb R/\mathbb Z)$. If almost every parallel circle has
length at least $L$, integration of the Cauchy--Schwarz inequality along
the circles gives area at least $mL^2$. Our task is therefore to construct
such a metric with area close to $e^{2t}b$.

\smallskip
\noindent\emph{The metric on the cylinders.}
Take the composite of the $k$ marked holomorphic representatives
with target $X_0$ and source $Y$, on its domain of definition.
Restrict it over $X_0$ minus $\chi_0(A)$ and the zeros of $q$.
This restriction is a covering; let $V$ be its domain and put
$E\defeq Y\setminus V$, including $\psi(A)$ in $E$.
We regard $Y$ as a compact surface when considering its topology or a
smooth background metric $\dif s_0$.
On $V$, the map from $Y$ to $Y_t$ supplied by their markings is
the affine stretch in the lifted flat coordinates. On $E$ it is
conformal almost everywhere. To see this, consider an orbit that
first leaves $\Omega$ at step $j<k$. Both pull-backs assign the
fixed structure at that point and pull it back through the preceding
$j$ steps. The remaining fibres omitted from the domain of the
composite are null sets. Thus $Y$ is the reference surface
for the construction, including when $\Omega$ is a proper subset
of $\Sigma$.

We first describe how to transfer any chosen length element to the
deformed surface. On $V$, replace $h(z)|\dif z|$ by
$e^t h(z)|\dif z_t|$ on $Y_t$, where
$z_t=e^t x+i e^{-t}y$. Expressed on $Y$, this new length element is
\begin{equation}\label{eq:cylinder-length}
 h(z)\sqrt{e^{4t}\,\dif x^2+\dif y^2}.
\end{equation}
It dominates the original length, agrees with it on vertical segments,
and multiplies area by $e^{2t}$. On $E$ transfer the length element
conformally almost everywhere, preserving its area. To begin, take
$|\dif z|/\ell_D$ in each $D\in\mathcal D_\alpha$, where $\ell_D$ is its
flat circumference, and take zero elsewhere. Each closed vertical leaf
in $D$ has length one. The reference area in $D$ is its width divided
by $\ell_D$, so the total reference area used so far is exactly $b$.

\smallskip
\noindent\emph{Additional densities to control short curves.}
The cylinder metric alone does not control curves outside the lifted
cylinders. We add length elements of arbitrarily small $L^2$ norm on
$V$ to do so. First add $\varepsilon\,\dif s_0$ on all of $Y$, with
$\varepsilon>0$. On any compact regular rectangle where
$\dif s_0=\rho(z)|\dif z|$ with $\rho\geq c>0$, a path of horizontal
variation $u$ then has length at least $\varepsilon c e^{2t}u$ by
\eqref{eq:cylinder-length}. Thus short paths become vertical on
compact subsets of $V$. It remains to control paths approaching $E$.

A loop in the class of $\alpha$ has $\dif s_0$-length at least some $s>0$.
Indeed, every subset of sufficiently small diameter lies in a disc
containing at most one marked point. Choose $N$ with $Ns>1$ and an open
neighbourhood $O$ of $E$. Add $N\,\dif s_0$ on $O$. After division by
$e^{2t}$, the area of this density alone is
\[
 N^2\operatorname{area}_0(O\cap V)
       +e^{-2t}N^2\operatorname{area}_0(E).
\]
The first term can be made arbitrarily small by the choice of $O$.
Thus loops wholly contained in $O$ have length greater than one,
even when $E$ has positive area. We must also exclude short limiting
curves that cross the boundary of the covering domain. For this we construct two
more densities: every vertical arc in $V$ ending on $E$ will have
infinite reference length, whether its flat travel time is finite
or infinite.

First consider finite flat time. Parametrise a regular vertical
trajectory by flat arclength. If it ends after finite time, its
projection must reach a zero or a marked point.
Otherwise the projected trajectory extends in a regular chart, as does
its lift by the covering property. Only finitely many vertical rays
issue from the zeros and marked points on the target. Their lifts form a null set
in $V$, since there are at most countably many sheets. Given $\eta>0$,
cover this union by an open set $U_j\subset V$ of smooth area less
than $\eta^2 4^{-j}$ for each $j\geq1$. The length element
$\sum_{j\geq1}{\bf1}_{U_j}\,\dif s_0$ has $L^2$ norm at most $\eta$.
Its density is infinite on the rays, so that every nonconstant subarc
of a lifted ray has infinite length.

Now suppose a trajectory approaches $E$ in infinite flat time.
We need a density with finite area but infinite length along such
a trajectory. Take an open horizontal interval $I$ in a regular
rectangle of $V$, and flow it vertically in both directions for
flat times of absolute value less than $T$, stopping at any singularity.
The open set swept out has flat area at most $2T|I|$, since initial
position and signed flow time give local area-preserving coordinates.
A choice of orientation over $I$ suffices. On the set swept out for
$T=2^{j+1}$ put the density $2^{-j}|\dif z|$. Its $L^2$ norm is at
most $2\sqrt{|I|}\,2^{-j/2}$. The sum for $j\geq0$ has finite norm,
whereas a trajectory from $I$ has length at least one on each of the
time intervals $[2^j,2^{j+1}]$ that it traverses. The same estimate holds
in the opposite direction and allows backtracking. Take the central
transversals of a countable cover by regular rectangles. Multiply their
respective densities by positive constants sufficiently small that the
sum has norm at most $\eta$. This yields the claimed length property on
every trajectory. Both auxiliary densities are lower semicontinuous
as weights relative to $\dif s_0$ on $V$, and remain so when extended by
zero on $E$.

\smallskip
\noindent\emph{Limits of short circles.}
We now show that the constructed metric gives the required lower
bound on circle lengths. Transfer the sum of the preceding length
elements to $Y_t$ by \eqref{eq:cylinder-length} and the stated rule
on $E$. In any embedded annulus on $Y_t$, the inverse marking is
absolutely continuous on almost every parallel circle. By Fubini's
theorem, the change-of-length formula also holds on almost every
such circle for the chosen measurable densities. We use only these
circles in the length--area estimate.

\smallskip
\noindent\emph{The limit of a sequence of short circles.}
Suppose that, for a sequence $t\to\infty$, such circles of class $\alpha$
have length at most $1-\delta$, for some $\delta>0$. Their inverse images
on $Y$ have smooth lengths bounded by $1/\varepsilon$. Parametrise them
at constant smooth speed and pass to a uniformly convergent subsequence.
The limit is nonconstant, by the small-disc observation above. On
every subarc contained compactly in a regular rectangle, horizontal
variation tends to zero by \eqref{eq:cylinder-length}. The limit
therefore follows a vertical leaf wherever it belongs to $V$.

The limiting path has finite length in each auxiliary density.
Indeed, for uniformly Lipschitz paths, weighted length is lower
semicontinuous under uniform convergence when the weight is
nonnegative and lower semicontinuous. Approximate the weight from
below by continuous weights and use lower semicontinuity of length
for each of them.

We can now use the two trajectory densities. Consider a connected
interval of parameters on which the limiting path
is in $V$. If an endpoint of the interval maps to $E$, the path must
approach a finite endpoint of its vertical trajectory or pass through
unbounded flat times, since a compact interval of regular flow times
has compact image in $V$. The two densities just constructed exclude
both possibilities. Consequently the whole loop is in $V$ or the
whole loop is in $E$. In the latter case the approximating circles are
eventually in $O$ and have length at least $Ns>1$.

The limiting loop thus lies in $V$. It retains the class of $\alpha$,
since its image stays a positive distance from $\psi(A)$. A loop following a
nonperiodic regular leaf contracts along the leaf, since its parameter in
the interval of flow times returns to its initial value. Our loop must
therefore wind around a periodic leaf. Its projection is again a
regular periodic leaf, and the cylinder containing the latter has a
finite-degree lift through the former. The limiting loop has nonzero
winding in this lift, whose core curve represents $\alpha$ up to orientation
because an essential simple closed curve does not represent a proper power in the surface group. Our original density
there gives the loop length at least one. Its compact image lies inside
this cylinder, as do all sufficiently close approximating loops.
Lower semicontinuity of length in the cylinder contradicts their
length bound $1-\delta$.

We have proved the required length bound: for any fixed choice of
auxiliary densities, the relevant circles have length at least
$1-o(1)$, uniformly over embedded annuli in the class of $\alpha$.
It remains to bound the area of the metric. Given $a>0$, choose
$\varepsilon$, $O$ and the two trajectory densities so that their total auxiliary
$L^2$ norm on $V$ is at most $a$. The $L^2$ triangle inequality bounds
the total area there by $e^{2t}(\sqrt b+a)^2$. The area on $E$ is bounded
independently of $t$. It follows from the annulus length--area estimate
that
\[
 \limsup_{t\to\infty}e^{-2t}\Mod_{\tau_{k,t}}(\alpha)
       \leq(\sqrt b+a)^2 .
\]
Letting $a\to0$ proves \eqref{eq:cylinder-asymptotic}, also when
$\mathcal D_\alpha$ is empty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cylinder-obstruction}]
We first show that the cylinder core curves and their essential closed
preimages form a multicurve. We then use the limit in \eqref{eq:cylinder-asymptotic} to
estimate powers of its transition matrix.

Let $\gamma$ be an original cylinder core curve, of transverse weight
$w_\gamma$. To see that this curve is essential, observe that a disc bounded by a regular
flat geodesic needs total curvature $2\pi$, while a single simple
pole supplies only $\pi$ and zeros have nonpositive curvature.
Distinct maximal cylinders have distinct classes of core curves, since the
unmarked annulus between parallel regular leaves has total curvature
zero and hence contains no zero. Applying \eqref{eq:foliation-duality}
to $i(G,F)\geq w_\gamma i(\gamma,F)$ gives
$w_\gamma N_\tau(\gamma)\leq N_\tau(G)$ at every $\tau$.
Together with \eqref{eq:ray-bound}, this gives a constant $C$ independent of $k,t$ with
\begin{equation}\label{eq:cylinder-weight}
 \Mod_{\sigma^k\tau_t}(\gamma)
 \geq \frac{w_\gamma^2}{\Ext_{\sigma^k\tau_t}(G)}
 \geq \frac{w_\gamma^2 e^{2t}}{C}.
\end{equation}

To compare the core curves with their preimages, consider an essential
closed lift $\delta$ after $k$ pull-backs of an original core curve
$\beta$. If its degree is $d$ and the original cylinder
has modulus $m_\beta$, the lifted annulus gives
$\Mod_{\sigma^k\tau_t}(\delta)\geq e^{2t}m_\beta/d$.
The intersection inequality on the same surface now gives
\[
 i(\gamma,\delta)^2
 \leq\frac{1}{\Mod_{\sigma^k\tau_t}(\gamma)\Mod_{\sigma^k\tau_t}(\delta)}
 \longrightarrow 0.
\]
Thus each original core curve is disjoint up to isotopy from every
essential closed preimage of any original core curve. The same comparison
gives disjointness between preimages obtained after different numbers
$i\leq j$ of pull-backs. Start with the original core curve whose lift is
taken through $i$ steps, and the intermediate preimage of the other
core curve after $j-i$ steps. Choose disjoint representatives of these
classes and lift them through the remaining $i$ steps, using parallel
representatives if the intermediate classes coincide.

Every intermediate closed lift leading to an essential curve is
itself essential, by Lemma~\ref{lem:finite-disc-lift}. All comparisons
above are relative to $A$.

After identifying isotopic classes, the original core curves and all their
essential closed preimages therefore give a pairwise disjoint family
$\Gamma$ of at most $3g-3+\#A$ classes. It is stable by construction.

We now estimate the transition matrix. Write $T$ for this matrix,
with a column for each target class. Set $m_\beta$ equal to the original modulus for
each cylinder core curve and zero on the remaining classes of $\Gamma$.
Degrees multiply under composition, and essential final lifts have
only essential intermediate classes. The sum on the right of
\eqref{eq:cylinder-asymptotic} is therefore $(T^k m)_\alpha$ for each
$\alpha\in\Gamma$. This remains valid for an infinite collection of
parallel lifts by summation of nonnegative terms. Combining \eqref{eq:cylinder-weight} with
\eqref{eq:cylinder-asymptotic} gives
\[
 (T^k m)_\gamma\geq w_\gamma^2/C \qquad(k\geq1).
\]
The right-hand side is positive and independent of the number of
pull-backs. If the spectral radius of $T$ were less than one, its
powers would tend to zero, contradicting this lower bound.
This proves the theorem. The limit in
\eqref{eq:cylinder-asymptotic} was taken at fixed $k$ throughout.
\end{proof}

For a foliation coming from a Perron vector, the same asymptotic
calculation gives upper and lower bounds on the limiting proportions
$L_k$. It therefore determines their exponential rate.

\begin{corollary}\label{cor:perron-rate}
For the foliation $G$ of Proposition~\ref{prop:ordinary-ray}, the
largest $a>0$ for which $L_k\ge ca^k$ holds with some $c>0$ is $\lambda=\rho(T)$. In
particular $\lim_{k\to\infty}L_k^{1/k}=\lambda$.
\end{corollary}
\begin{proof}
Normalise the weights of $G$ at $X_0$ as in
\eqref{eq:initial-ray-mod}, and scale $v$ so that the weight on
$\alpha$ is $\sqrt{v_\alpha}$. Proposition~\ref{prop:ordinary-ray}
gives $L_k\ge s^{-2}\lambda^k$. For the reverse bound, let $m$ be the
vector of the moduli of the cylinders of $G$ at $X_0$, with zero
entries on the remaining classes of $\Gamma$. Then $m\le b v$
coordinatewise for some $b>0$. For any $\alpha$ with $v_\alpha>0$,
extremal length duality gives $\Mod_{\widetilde\tau}(\alpha)\ge v_\alpha/\Ext_{\widetilde\tau}(G)$
for every $\widetilde\tau\in\Teich(\Sigma,A)$. In the limit along $\sigma^k\tau_t$,
Proposition~\ref{prop:cylinder-asymptotic} gives
\[
 v_\alpha L_k\le (T^km)_\alpha\le b\lambda^k v_\alpha .
\]
The first inequality counts precisely the essential lifts of the
initial cylinders in class $\alpha$, as in the preceding proof.
Together with the lower bound, this bounds the sequence above and
below by constant multiples of the same exponential sequence,
which gives both assertions.
\end{proof}

\section{Comparing the area at two points of the ray}\label{sec:area}

To treat the case where $G$ has no cylinder, we will need to follow where the area of a quadratic differential lies as we move along the ray. A bound on its total area alone will not suffice. The estimates in this section use only condition~\eqref{eq:ray-bound}, so they also apply when $G$ has closed leaves. Write $C\defeq c^{-1}$, with $c$ as in \eqref{eq:ray-bound}, and put $\tau_{j,t}\defeq\sigma^j\tau_t$. Choose a positive integer $k$, which remains fixed throughout this section. Choose representatives $(Y_{j,t},\psi_{j,t})$ successively by the pull-back construction, starting with $(Y_{0,t},\psi_{0,t})=(X_t,\chi_t)$. The resulting holomorphic maps between the underlying surfaces give the diagram
\[
 Y_{k,t}\dashrightarrow Y_{k-1,t}\dashrightarrow\cdots
          \dashrightarrow Y_{1,t}\dashrightarrow X_t .
\]
Each dashed arrow is defined on the image of $\Omega$ in its source marking. Write $H_t$ for their composite on the set where all $k$ arrows are defined. Remove the marked points and the zero set $Z(q_t)$ from $X_t$, and let $V_t\subset Y_{k,t}$ be the part of this domain lying over the remaining set. Then $H_t\colon V_t\to X_t\setminus(A\cup Z(q_t))$ is a covering: each individual arrow covers the complement of its singular values, and a marked point in the domain maps to a marked point. We call $V_t$ the regular domain of this composite. Here and below we identify $A$ with its image in each marking.

Let $\phi_t\defeq\chi_t\circ\chi_0^{-1}\colon X_0\to X_t$ be the affine change of marking and let $\psi_t\defeq\psi_{k,t}\circ\psi_{k,0}^{-1}\colon Y_{k,0}\to Y_{k,t}$ denote its lift in the marked pull-back construction. These maps can be chosen to commute with the diagram, so $H_t\circ\psi_t=\phi_t\circ H_0$ on $V_0$. There, in coordinates of the lifted target differentials, $\psi_t$ is the same affine stretch as $\phi_t$. On $Y_{k,0}\setminus V_0$, its complex dilatation is zero almost everywhere.

To see the latter assertion, consider a point whose orbit first leaves $\Omega$ at step $j<k$. Its new structure is obtained by pulling the fixed reference structure at the exit point back through the first $j$ arrows, for both target structures. The other deleted fibres have measure zero. Using the actual levels $Y_{j,t}$ is important when $\Sigma\setminus \Omega$ has positive area.

On $Y_{k,t}$ take the Hubbard--Masur differential $r_t\defeq q_{Y_{k,t},\psi_{k,t}}(G)$ for the \emph{same} measured foliation $G$. Define
\[
 \eta_{k,t}\defeq e^{2t}r_t,\qquad
 E_t\defeq\|\eta_{k,t}\|_1=e^{2t}\Ext_{\tau_{k,t}}(G),\qquad
 \nu_t\defeq\psi_t^*|\eta_{k,t}|.
\]
Thus $\nu_t$ is a positive measure on $Y_{k,0}$: it assigns to a region the $|\eta_{k,t}|$-area of its image under $\psi_t$. The differential $H_t^*q_t$ plays a different role. Its area on an infinite-sheeted covering would be infinite, and we use it only to specify a direction on $V_t$.

For $s<t$, the comparison map $h\defeq\psi_t\circ\psi_s^{-1}\colon Y_{k,s}\to Y_{k,t}$ has dilatation at most $e^{2(t-s)}$. Distortion of extremal length therefore gives $E_s\le E_t$, while \eqref{eq:ray-bound} gives $E_t\le C$. Set $E\defeq\lim_{t\to\infty}E_t$, so $0<E_0\le E\le C$. Boundedness of these numbers says little, by itself, about where the area lies. We next compare the area assigned to the same region at two different times.

\begin{lemma}\label{lem:area}
On the reference source the rescaled measures satisfy
\begin{equation}\label{eq:variation}
 \|\nu_t-\nu_s\|_{\rm TV}
   \le (E_t-E_s)+2\sqrt{2E(E_t-E_s)}\qquad(0\le s<t).
\end{equation}
Here total variation is the integral of the absolute value of a density difference. On $V_t$ write $\theta_t$ for the argument of $r_t/H_t^*q_t$ wherever $r_t\ne0$. Then
\begin{equation}\label{eq:angle}
 \int_{Y_{k,t}\setminus V_t}|\eta_{k,t}|
   +\int_{V_t}(1-\cos\theta_t)\,|\eta_{k,t}|
     \longrightarrow 0\qquad(t\to\infty).
\end{equation}
\end{lemma}

\begin{proof}
We first use the extremal property of $r_s$ to obtain an estimate for a convex family of conformal metrics. Fix a smooth conformal background metric on $Y_{k,s}$, with area element $\dif A$. The density $\rho_s$ of $|r_s|^{1/2}$ minimises area among the following conformal metrics. In every embedded annulus in an essential class $\beta$, require that almost every circle parallel to the core curve, in a round annulus coordinate, have length at least $i(G,\beta)$. Indeed, integration along the circles of any one annulus gives a lower bound for area equal to its modulus times $i(G,\beta)^2$. Taking suprema first over annuli and then over $\beta$ gives $\Ext_{\tau_{k,s}}(G)$ by \eqref{eq:duality}. For $\rho_s$ the transverse measure of a core curve is at most its flat length, so this lower bound is attained.

Call a density satisfying these length conditions admissible. Such densities form a convex set. If $b$ is another admissible density, the midpoint has area at least that of $\rho_s$. Expanding this inequality gives
\begin{equation}\label{eq:midpoint}
           \|b-\rho_s\|_2^2\le 2(\|b\|_2^2-\|\rho_s\|_2^2).
\end{equation}

We choose the comparison density $b$ using the structure at time $t$. On $Y_{k,t}$ transverse measure for $G$ is $|\operatorname{Re}\sqrt{r_t}|$ on tangent vectors. At almost every point of $Y_{k,s}$, let $b$ be the operator norm of the real covector $h^*(\operatorname{Re}\sqrt{r_t})$ in the background metric. Either choice of square root has the same norm. The density $b$ is admissible: the transverse measure of an image core curve is bounded by the $b$-length of the core curve. In each annulus coordinate the chain rule applies on almost every parallel circle by absolute continuity of quasiconformal maps on lines, including the portions outside $V_s$. The largest singular value squared of $\dif h$ is at most $e^{2(t-s)}$ times its Jacobian, whence
\[
       e^{2s} b^2\,\dif A\ \le\ e^{2t}h^*|r_t| .
\]
The two sides have integrals between $E_s$ and $E_t$. The excess of the right-hand measure over the left has total mass at most $E_t-E_s$. For the remaining difference, use
$\|b^2-\rho_s^2\|_1\le\|b-\rho_s\|_2\|b+\rho_s\|_2$
and \eqref{eq:midpoint}. After multiplication by $e^{2s}$ this is at most $2\sqrt{2E(E_t-E_s)}$. Pull both measures back by $\psi_s$ to $Y_{k,0}$ to obtain \eqref{eq:variation}.

The same comparison also detects the difference between the directions of $r_t$ and $H_t^*q_t$. To prove \eqref{eq:angle}, divide the left-hand density in the preceding display by the right-hand density. In a regular flat coordinate for $H_t^*q_t$, the covector points in the direction specified by a square root of $r_t/H_t^*q_t$. With $u\defeq t-s$ the ratio is
\[
       \cos^2(\theta_t/2)+e^{-4u}\sin^2(\theta_t/2).
\]
Indeed the relative marking multiplies horizontal displacements by $e^u$ and vertical displacements by $e^{-u}$. Outside $V_s$ the map $h$ is conformal almost everywhere, and the ratio is $e^{-2u}$. Set $s=t-1$. The integral of one minus this ratio against $|\eta_{k,t}|$ is at most $E_t-E_{t-1}$, which tends to zero. Since $1-\cos\theta=2\sin^2(\theta/2)$ this proves \eqref{eq:angle}.
\end{proof}

By \eqref{eq:variation} the measures $\nu_t$ converge in total variation
on the reference source to a finite measure $\nu^{(k)}$, of total mass
$E=1/L_k$. Thus we may choose a region using its geometry at a late
time and still compare its mass at every later time. The measure
depends on the fixed number $k$ of pull-backs.

To compare the same differential through the diagram, we define the intermediate differentials by pushforward. For $j<k$ let $\eta_{j,t}$ be the pushforward of $\eta_{k,t}$ through the first $k-j$ arrows from the deepest source. Thus, on each regular target disc, we sum the pull-backs of $\eta_{k,t}$ by the inverse branches of this partial composite. The sum of their $L^1$ norms is at most $E_t$, so the mean-value inequality gives local normal convergence on smaller discs. The resulting holomorphic differential is integrable, hence has at most simple poles at the deleted marked points. Its $L^1$ norm can only decrease under a further pushforward.

We next use \eqref{eq:angle} to show that the loss of $L^1$ norm under these pushforwards tends to zero. Project each branch contribution onto the direction of the target differential: in a flat coordinate with $q_t=\dif z^2$ take the real part of its coefficient. The integral of the real projection at level zero is $\int_{V_t}\cos\theta_t\,|\eta_{k,t}|=E_t-o(1)$, by change of variables. At level $j$ the same projection, using the remaining composite pulled back from $q_t$, has the same integral on its regular domain. Contributions there sum just as they do at level zero. Since $\|\eta_{j,t}\|_1\le E_t$, it follows both that $\|\eta_{j,t}\|_1=E_t-o(1)$ and that the corresponding angular integral in \eqref{eq:angle} tends to zero on the intermediate regular domain. Thus cancellation reduces the $L^1$ norm by only $o(1)$ at every intermediate step.

In particular, consider the two positive measures
$(H_t)_*(|\eta_{k,t}|\big|_{V_t})$ and $|(H_t)_*\eta_{k,t}|$.
The first adds the positive area contributions of the inverse branches.
For the second, we first add their quadratic differentials and then take
the absolute value. The first measure therefore dominates the second.
Their total masses both tend to $E$, so their difference in total
variation is $o(1)$.

\section{A component carrying mass}\label{sec:component}

In this section we show that a limiting component retaining positive
mass provides the curves of a Levy cycle. Section~\ref{sec:exit} will
show that such a component must occur when $G$ has no cylinder. We first
describe the limiting surfaces and specify the measure whose mass we follow.

Consider a sequence \(t_n\to\infty\). After passing to a subsequence the
surfaces \(X_{t_n}\), with their marked points, converge in the
Deligne--Mumford compactification to a stable surface. This limit allows
disjoint simple closed curves to shrink to nodes. A component of the limit is a compact Riemann surface with a
finite set of distinguished points, consisting of the original marked points and the points
at which two branches meet. On compact subsets
away from these points the complex structures converge, and each node
gives a long annulus joining its two ends \cite{HK}*{\S\S8--9}. On such a
component a further subsequence of \(q_{t_n}\) converges locally to a
quadratic differential \(Q\). The local mean-value inequality gives
compactness, since \(\|q_{t_n}\|_1=1\). By exhaustion \(Q\) is integrable,
so it extends over the distinguished points with at most simple poles.
It may vanish identically on some components.

Write \(p\defeq\# A\) and \(r\defeq3g-3+p\), and assume \(r>0\). Put \(C\defeq1/c\), where \(c\) is the constant in \eqref{eq:ray-bound}. For this section
fix the number of pull-backs
\[
       D\defeq4g-2+p,\qquad
       k\defeq 1+r\bigl(1+\lfloor\log_2D\rfloor\bigr).
\]
There are at most $r$ distinct essential classes represented by disjoint
curves. We will use $D$ to bound the product of the degrees along a chain
of boundary circles. This choice of $k$ will leave enough consecutive
degree-one lifts to force a repeated curve class.
Let \(\lambda_t^X\) be the positive measure obtained by mapping
\(\lvert\eta_{k,t}\rvert\) on the regular domain \(V_t\) forward by
\(H_t\). Write \(\lambda_t\) for this measure pulled back to \(X_0\) by \(\phi_t\). For a compact
part of a limiting component, mass will mean the \(\lambda_{t_n}^X\)-mass
of its image in \(X_{t_n}\).

\begin{proposition}\label{prop:thick-levy}
If a compact subset of the smooth part of a limiting component, disjoint
from the marked points, has mass bounded below by a positive constant along a subsequence, then \(f\)
has a Levy cycle.
\end{proposition}

The proof starts by finding a disc on one inverse sheet on which a
definite amount of area survives. Continuing this disc round loops
gives a finite cover of the component. The boundary circles of this
cover will give the curves in the Levy cycle.

\subsection{A disc on one inverse sheet}
In the fixed markings,
\[
               \lambda_t=(H_0)_*(\nu_t|_{V_0}).
\]
Consequently $\lambda_t$ converges in total variation on $X_0$ to
$\lambda^{(k)}\defeq (H_0)_*(\nu^{(k)}|_{V_0})$. Here $\nu_t$ is the rescaled area on $Y_{k,0}$, while $\lambda_t$
counts its image area on $X_0$, including the contributions from
all inverse sheets. By \eqref{eq:angle}
$Y_{k,0}\setminus V_0$ carries no limiting mass, so $\lambda^{(k)}(X_0)=E$.
For each fixed \(s\), the measure \(\lambda_s\) is absolutely continuous
with respect to \(\lvert q\rvert\). Indeed, in a regular disc it is a
sum of absolutely continuous measures over countably many inverse
branches, and the excluded fibres have zero area. Since the affine
deformation preserves flat area, it follows that
\begin{equation}\label{eq:component-ac}
        \int_{B_n}|q_{t_n}|\longrightarrow0
        \quad\Longrightarrow\quad
        \lambda^X_{t_n}(B_n)\longrightarrow0
\end{equation}
for arbitrary measurable \(B_n\subset X_{t_n}\).
Indeed the limiting measure $\lambda^{(k)}$ is also absolutely
continuous with respect to $|q|$, by convergence in total variation.
The inverse affine map $\phi_{t_n}^{-1}$ preserves the flat area of $B_n$.
Absolute continuity for the one fixed measure $\lambda^{(k)}$, followed
by total variation convergence, gives \eqref{eq:component-ac}.

We also need to restrict attention to finitely many sheets over each point.
Given \(\varepsilon>0\), there is a compact \(K\subset V_0\) outside
which \(\nu_t\) has mass less than \(\varepsilon\) for all sufficiently
large \(t\). In fact, \eqref{eq:angle} makes the mass outside \(V_0\)
small. At a single late time choose a compact subset of \(V_0\) by inner
regularity, then apply \eqref{eq:variation}. Cover \(K\) by \(N\)
open sets on which \(H_0\) is injective. The set \(\psi_t(K)\subset
Y_{k,t}\) then meets each fibre of \(H_t\) in at most \(N\) points.

Suppose the hypothesis of Proposition~\ref{prop:thick-levy} holds.
By \eqref{eq:component-ac}, the limit \(Q\) on the indicated component
is nonzero. Small neighbourhoods of its zeros in the compact set have
arbitrarily small flat area for large \(n\). Covering the remaining
compact part by finitely many coordinate discs and passing to a
subsequence therefore gives coordinate discs
\(U'\Subset U\Subset U^+\) in the regular locus of \(Q\) such that
\(U'\) receives mass at least \(2a>0\). We use the same letters for
the corresponding discs on the approximating surfaces. Choose
\(\varepsilon<a\) above. For every inverse branch of \(H_{t_n}\) on
\(U^+\), write \(b_i\) for the coefficient of the differential obtained
by pulling \(\eta_{k,t_n}\) back along that branch. In the disc coordinate, the mean-value
inequality gives
\[
      \sup_{U'}|b_i|\ \le\ C_U\int_U |b_i(z)|\,\dif x\,\dif y .
\]
The image of \(K\) contributes at least \(a\) to the mass on \(U'\),
and over each point at most \(N\) branches contribute to this part.
Hence some sheet above \(U\) carries an amount bounded below, uniformly
in \(n\), by a positive constant depending only on \(a,N,U',U\).
For instance one may use \(a/(2N\,\operatorname{area}(U')C_U)\), by bounding the pointwise contribution from the compact set by \(N\sup_i\sup_{U'}|b_i|\) and integrating over \(U'\). Keep this sheet and its images at levels \(0,\ldots,k\). Each image
sheet over \(U\) also carries a definite amount of \(\lvert\eta_{j,t_n}\rvert\).
Indeed, the sum of the $L^1$ norms of the branch contributions exceeds
the $L^1$ norm of their sum by at most the total loss under the corresponding
partial pushforward. This loss tends to zero by the consequence of
\eqref{eq:angle} proved at the end of Section~\ref{sec:area}.

\subsection{Continuing the sheet}
Let \(P\) be the chosen component with its distinguished points and
the zeros of \(Q\) removed. We may remove one additional ordinary
point away from \(U\) so that \(P\) has at least one puncture. This
ensures that the compact pieces obtained by deleting small punctured
discs have boundary circles, which we use in the next subsection.
Fix a basepoint in \(U\). The sheets just selected specify a lift of this point at each level.

For each based loop in \(P\) and each level, record whether its lift
from the chosen point closes. Any given finite collection of loops
lies in a compact part of \(P\), and we can make this test in the
actual coverings for large \(n\). Homotopic loops give the same
answer, since a homotopy also has compact image. The fundamental
group is countable. Pass to a diagonal subsequence so that the answer
at every level is eventually constant for each element. At level \(j\)
the elements with a closed lift form a subgroup of \(\pi_1(P)\). These subgroups are nested as \(j\) increases. They define connected coverings
\(L_j\colon P_j\to P\), each with a chosen point over the basepoint,
and maps \(P_j\to P_{j-1}\) commuting with the projections. At level
zero we have \(P_0=P\).

Every compact piece of \(P_j\) occurs in the actual surfaces for
sufficiently large \(n\). For this, we need to know both when two lifted paths end on the same
sheet and when they do not. Cover the piece by finitely
many lifts of coordinate discs in \(P\). Name each lift by a path
from the basepoint. At an overlap, equality of two sheets is decided
by lifting the loop obtained by following the first path and returning
along the second. This finite list of identifications and distinctions between sheets is
eventually unchanged. It therefore places the piece in the actual
cover with exactly the prescribed identifications. Its conformal
charts are the lifted target charts and converge on compact subsets.
Paths projected from level \(j\) to level \(j-1\) have the same names,
so these placements respect the original one-step maps.

The mean-value inequality and the bounded $L^1$ norms of
\(\eta_{j,t_n}\) now give, by exhaustion, differentials \(R_j\) on
\(P_j\) with finite $L^1$ norm. They are nonzero, since compact convergence on the selected lift of
\(U^+\) retains its positive mass on \(U\).
On this disc \eqref{eq:angle} makes \(R_j/L_j^*Q\) nonnegative real.
The ratio is holomorphic and therefore constant. By continuation,
\[
                      R_j=c_jL_j^*Q,\qquad c_j>0,
                      \qquad 0\le j\le k .
\]
Every sheet over an ordinary disc thus carries the same positive
\(R_j\)-area. An infinite-degree limit would therefore have infinite area, even if some marked values had coalesced in forming the component. Thus \(L_j\) has finite degree. It follows that $(L_j)_*R_j=c_j(\deg L_j)Q$ and $\|(L_j)_*R_j\|_1=\|R_j\|_1$ on this component.

Fill each puncture of \(P_j\) by a point. The resulting compact surfaces
\(\widehat P_j\) carry meromorphic differentials \(R_j\) with at most
simple poles, and the maps between successive levels extend to branched
covers \(h_j\colon\widehat P_j\to\widehat P_{j-1}\). We have
\(R_j=(c_j/c_{j-1})h_j^*R_{j-1}\). If we remove small discs about
the added points, the remaining compact bordered surfaces occur
simultaneously at all levels in the actual covers. Indeed, there are
now only finitely many sheets and transitions for a set of generators,
and the finite list of loop tests just described can be applied to all of them together. We can
choose these compact surfaces as inverse images of one compact
bordered surface in \(P\). In particular, corresponding boundary
circles in the original one-step maps cover one another with their
specified degrees. The discs used to fill the abstract covers need
not be embedded in the ambient marked surfaces.

\subsection{Which boundary circles are essential?}
We now relate the boundary circles of the limiting covers to curves
on the original marked surfaces. A winding formula will serve two purposes:
it will bound the orders at the added points, increased by two, by $D$, and it will
show that at least one boundary circle is essential.

Let \(z_i\) be one of the added points at a given level, and write
\(m_i=\operatorname{ord}_{z_i}R_j\). Orient its small boundary circle
positively about \(z_i\). The winding number of
\(R_j(\dot\gamma_i,\dot\gamma_i)\) is \(m_i+2\).
Choose the circle free of zeros. Convergence preserves its winding
number for \(\eta_{j,t_n}\) in the actual surface. Let \(B\) be a
connected complementary region of the embedded bordered surface and
include its marked points when computing \(\chi(B)\). The orientations
just specified are its boundary orientations. Thus
\begin{equation}\label{eq:cap-turning}
 \sum_{\gamma_i\subset\partial B}(m_i+2)
       =2\chi(B)+\sum_{z\in\operatorname{int} B}
                    \operatorname{ord}_z\eta_{j,t_n}.
\end{equation}
Indeed, choose a nonvanishing tangent frame on \(B\). The winding of
the coefficient of the differential on the whole boundary is the sum
of its orders at zeros and poles in the interior, with poles counted negatively. The boundary tangent turns \(\chi(B)\)
times in this frame, and occurs twice in the evaluation of the
differential. On the entire marked surface the total order of zeros
is at most \(4g-4+p\). Since \(\chi(B)\le1\) and \(m_i\ge-1\), we get
\begin{equation}\label{eq:cap-order}
                         1\le m_i+2\le D .
\end{equation}
Several boundary circles can meet a single complementary region, as
happens for the two ends of a nonseparating node. Equation~\eqref{eq:cap-turning}
counts all of them together.

Consider the bordered surface at level \(k-1\), the target of the last
one-step cover. It cannot be contained in a disc with at most one marked point.
A disc cannot contain a handle. In the genus-zero case the differential
on its compactification is a nonzero integrable differential on a
sphere, so at least four of the added points are simple poles. Were the
bordered surface contained in such a disc, all but its outer boundary
circle would bound disjoint complementary discs inside it. For a pole
with such a complementary disc, \eqref{eq:cap-turning} gives signed
divisor count \(-1\) in that disc. It must contain a marked pole of
\(\eta_{k-1,t_n}\). There can be at most one such complementary disc and one
outer boundary circle, which cannot account for the four simple poles.

Suppose all its boundary circles were trivial or peripheral. Each would
bound a disc containing at most one marked point on the side away from the
bordered surface, by the preceding paragraph. Gluing these discs back
shows that the inclusion of the bordered surface induces a surjection
on the fundamental group of the one-step target with its singular
values removed. Indeed each added disc contains at most one singular
value, and the loop about that value is already represented on the
boundary. The embedded bordered surface avoids all marked points, since any
marked point in the regular domain of the remaining arrows would map to a marked point
at level zero. Following a loop in the punctured target permutes the sheets of the
connected one-step cover. The finite cover over the bordered surface
would give a nonempty finite orbit under all these permutations, since
the loops in the bordered surface generate the target fundamental group.
This is impossible: connectedness makes the action on each fibre
transitive, whereas the degree of the one-step cover is infinite. Passing to a subsequence, we obtain an added point
\(z_{k-1}\) whose circle is essential at every \(n\).

Starting with this point, follow its images down to level zero:
put \(z_{j-1}\defeq h_j(z_j)\) and \(d_j\defeq\deg_{z_j}h_j\).
The resulting circle classes \(\alpha_{j,n}\) remain essential at
each level. In fact, suppose a target circle bounds a disc with at
most one marked point. Puncture the disc at that marked point, or at an ordinary point
when the disc contains no marked points. A closed lift of the circle bounds,
on the lifted side, a finite cyclic cover of the punctured disc.
The removal argument in Lemma~\ref{lem:finite-disc-lift}
fills in its centre.
Any marked point in the regular part would map to a marked point in the punctured disc.
The filled disc consequently contains at most one source marked point. This
would make the lifted circle trivial or peripheral.

\subsection{Comparing the curves in the original marking}
The punctured neighbourhood of \(z_j\) contains annuli of arbitrarily
large modulus. Each fixed compact subannulus occurs, with modulus
converging to its limiting modulus, at level \(j\) for large \(n\).
Its core curve represents \(\alpha_{j,n}\), since the annulus connecting it
to the chosen circle also occurs there. Hence
\[
                   \Mod_{\tau_{j,t_n}}(\alpha_{j,n})\longrightarrow\infty
                   \qquad (0\le j<k).
\]
In a coordinate where \(h_j\) is \(z\mapsto z^{d_j}\), the order of a
pulled-back quadratic differential, increased by two, is multiplied by
\(d_j\). By \eqref{eq:cap-order},
\begin{equation}\label{eq:component-degree}
          \prod_{j=1}^{k-1}d_j
         =\frac{2+\operatorname{ord}_{z_{k-1}}R_{k-1}}
                {2+\operatorname{ord}_{z_0}R_0}\le D .
\end{equation}

The order bound controls the degrees in this chain. The curves have
large annulus modulus on the different surfaces $Y_{j,t_n}$, and we
need to compare their classes in the original marking. We first show
that they are all short in the flat metric on $X_{t_n}$, then use
this to find disjoint representatives.
Let \(F\) be the horizontal measured foliation on \(X_0\).
For any essential simple class \(\beta\), the flat length on \(X_t\)
satisfies
\[
    \ell_{q_t}(\beta)\le e^t i(G,\beta)+e^{-t}i(F,\beta).
\]
Indeed, a flat length-minimising representative realises both transverse
variations, since in the completed universal cover its lift and a regular
leaf cannot bound a bigon. A representative running through a puncture
is approximated in its marked class by arbitrarily short detours. See also \cite{DLR}*{proof of Proposition~33}.
Integrating the elementary
inequality \(\lvert\dif z\rvert\le\lvert\dif x\rvert+\lvert\dif y\rvert\)
along this representative gives the asserted bound. The intersection inequality at
\(Y_{j,t}\) bounds the first term by
\(\sqrt C\,N_{\tau_{j,t}}(\beta)\), by the ray estimate.
Since the distance between \(\tau_{j,0}\) and \(\tau_{j,t}\) is at most \(t\),
distortion of extremal length gives
\(N_{\tau_{j,t}}(F)\le e^t N_{\tau_{j,0}}(F)\). For the second
term apply the same intersection inequality to \(F,\beta\). Together
these estimates give
\begin{equation}\label{eq:common-flat}
      \ell_{q_t}(\beta)\le
       (\sqrt C+N_{\tau_{j,0}}(F))N_{\tau_{j,t}}(\beta) .
\end{equation}
It follows that all the \(\alpha_{j,n}\) have lengths tending to zero
on the \emph{same} flat surface \(X_{t_n}\).

Choose a narrow fixed annular neighbourhood of the circle about \(z_0\),
away from the zeros and poles of $Q$. The $Q$-distance between its two
boundary circles is positive. Convergence on this annulus gives a
positive lower bound for the corresponding distances in \(X_{t_n}\). A class intersecting
\(\alpha_{0,n}\) must cross this annulus. Hence
\(i(\alpha_{j,n},\alpha_{0,n})=0\) for all large \(n\).
For \(j\ge l\), lift disjoint representatives of
\(\alpha_{j-l,n}\) and \(\alpha_{0,n}\) through \(l\) steps of the
original map, using parallel copies if the classes coincide.
The specified lifts represent \(\alpha_{j,n}\) and \(\alpha_{l,n}\).
This proves pairwise disjointness in the marking.

Finally, by \eqref{eq:component-degree} there are at most
\(\lfloor\log_2 D\rfloor\) arrows of degree greater than one.
Among the \(k-1\) arrows there must therefore be \(r\) consecutive
degree-one lifts. Otherwise each of the at most
\(1+\lfloor\log_2 D\rfloor\) intervening strings would have at most
\(r-1\) arrows, contrary to the choice of \(k\).
Fix one sufficiently large $n$. The \(r+1\) circles in this string
belong to at most \(r\) distinct isotopy classes of essential disjoint curves. The arrows in a shortest segment between two equal classes give the
required Levy cycle.
This proves Proposition~\ref{prop:thick-levy}.

\begin{samepage}
\section{The cylinders in the thin part}\label{sec:exit}

We now prove that the hypothesis of Proposition~\ref{prop:thick-levy}
must occur when the vertical foliation has no cylinder. If all mass
escaped from the limiting components, the annulus estimates below would
place it in long flat cylinders. The affine deformation of the ray
will then give a contradiction.

\begin{proposition}\label{prop:thick-mass}
Suppose that $G$ is a generalised Thurston obstruction with no
cylinder of closed leaves with positive transverse weight. For the number $k$ of pull-backs chosen in
Section~\ref{sec:component}, there is a sequence $t_n\to\infty$ and a
compact subset of the smooth part of a limiting component, away from
the marked points, whose images in $X_{t_n}$ receive a fixed positive amount
of $\lambda_{t_n}^X$-mass.
\end{proposition}
\end{samepage}

\begin{proof}
Suppose otherwise. On every subsequence converging in the
Deligne--Mumford compactification, the mass received by each such
compact subset tends to zero. The total mass tends to $E>0$ by
\eqref{eq:angle}. We first locate the mass that leaves the compact
subsets.

Fix $K_0>1$. Let $U_t\subseteq X_t$ be the union of the maximal flat cylinders for $q_t$ of modulus greater than $K_0$, in any direction. The original marked points are removed when defining a flat cylinder, including any marked point which is an ordinary point for $q_t$. We claim that
\begin{equation}\label{eq:long-cylinders}
                   \lambda_t^X(X_t\setminus U_t)\longrightarrow0 .
\end{equation}
The sphere case of the flat thick--thin decomposition appears in \cite{HSS}*{Theorem~5.2}. We include the annulus calculation, since it works equally at a nonseparating node.

Pass to a subsequence converging to a stable surface. Consider one of the long annuli approaching a node. In a logarithmic coordinate $w=u+iv$, it has the form $0<u<L$, with $v$ taken modulo $2\pi$ and $L\to\infty$. Its end circles lie in fixed coordinate annuli on the adjoining components. Shortening it by a bounded amount lets us keep both circles inside these coordinate annuli. Write $q_t=\varphi(w)\,\dif w^2$. Local bounds for $q_t$ give a uniform bound for $\varphi$ at the ends. If $a$ is its constant Laurent coefficient in $e^w$, then
\[
 |\varphi(w)-a|\le B(e^{-u}+e^{-(L-u)})\quad(1\le u\le L-1),
       \qquad 2\pi L|a|\le1 .
\]
Indeed, coefficients of the modes decreasing from either end are bounded there by the circle mean formula, and summation gives the first estimate. The integral of $|\varphi|$ on each circle is at least $2\pi|a|$, giving the second. This is also the collar estimate used in \cite{vanStrien}*{\S7.2}. There are finitely many such annuli, so we may suppose on each that $2\pi L|a|\to\delta$.

If $\delta=0$, the $q_t$-area beyond distance $T\ge1$ from both ends is at most $O(e^{-T})+o(1)$. Suppose instead that $\delta>0$. We will find a flat cylinder containing all but a small part of this area. On the strip
$3\log L<u<L-3\log L$ we have $\varphi/a=1+O(L^{-2})$. Its square root close to $1$ is periodic. Take a primitive on the universal strip and multiply by a constant $1+O(L^{-2})$ to make its increment under $w\mapsto w+2\pi i$ equal to $2\pi i$. The derivative differs from $1$ by $O(L^{-2})$.

Integration on line segments proves injectivity on the convex strip. After translation the primitive differs from the identity by $O(L^{-1})$ on a fundamental rectangle, hence on the whole strip by periodicity. Its image contains the straight strip trimmed by one further unit at either end: a circle of radius $1$ about any point of the smaller strip maps with winding number one about that point.

The quotient of this smaller straight strip is a flat cylinder of modulus tending to infinity. In its coordinate the flat metric is a constant multiple of the Euclidean metric. The area outside this cylinder and outside the fixed end bands of width $T$ is
\[
                     O(e^{-T})+O((\log L)/L).
\]
Indeed the omitted constant mode has density $O(1/L)$ on bands of total width $O(\log L)$, and the other modes are bounded by the exponential estimate. This calculation uses only the two ends of the annulus.

For fixed $T$ the end bands lie on compact parts of the components. Small neighbourhoods of the original marked points also have arbitrarily small flat area: on a fixed disc $|z|<R$ about such a marked point a differential has the form $b(z)\,\dif z^2/z$, with $b$ holomorphic. Monotonicity of the circle means of $|b|$ bounds its mass on $|z|<u$ by $u/R$ times the mass on $|z|<R$. Local convergence controls the area near ordinary zeros. Thus, after the compact parts are accounted for, the area omitted by the long cylinders can be made arbitrarily small by increasing $T$ and decreasing the radii of these neighbourhoods.

We now pass from flat area to $\lambda_t^X$-mass using \eqref{eq:component-ac}. For a prescribed mass error, first choose a flat-area tolerance by uniform absolute continuity, then choose $T$ and the radii, and only then go sufficiently far along the subsequence. The compact parts have vanishing mass by assumption. This proves \eqref{eq:long-cylinders} on the subsequence. Every sequence of times tending to infinity admits such a subsequence, which proves the claim.

Two distinct maximal flat cylinders of moduli at least $K_0$ have disjoint interiors. If their directions differ and the cylinders overlap, regular closed leaves through a point of overlap cross transversely. They realise positive intersection: a geodesic bigon in an unmarked disc is excluded by Gauss--Bonnet, since all its interior cone curvatures are nonpositive. The intersection inequality would then give $1\le i(\alpha,\beta)^2\le K_0^{-2}$, a contradiction. Parallel cylinders which meet extend to a common cylinder.

We also need to count the cylinders. Two disjoint regular isotopic core curves cobound an unmarked flat annulus: Gauss--Bonnet gives zero total curvature in this annulus, since its boundary is geodesic. Hence its interior contains no zero. Thus distinct maximal cylinders under consideration have distinct essential classes of core curves, and there are at most $r$ of them.

The affine stretch takes each maximal flat cylinder to a maximal flat cylinder on every other surface of the ray. Its modulus changes, but it corresponds to the same region in $X_0$. We now use total variation convergence to follow the mass of one such region until its modulus becomes small.

Choose $\varepsilon\defeq E/(4(r+1))$. By \eqref{eq:long-cylinders}
and total variation convergence, for every sufficiently large $t$,
\[
      \lambda^{(k)}\bigl(X_0\setminus\phi_t^{-1}(U_t)\bigr)<\varepsilon .
\]
The fixed measure $\lambda^{(k)}$ has total mass $E$. At one such time
some cylinder $D_*$ in the original marking has
$\lambda^{(k)}(D_*)\ge (E-\varepsilon)/r>\varepsilon$.

Let $(a_*,b_*)$ be the period vector of a core curve in the original flat coordinate, determined up to sign, and let $A_*$ be its flat area. At time $u$ the same cylinder has modulus
\[
                  \frac{A_*}{e^{2u}a_*^2+e^{-2u}b_*^2}.
\]
This follows by dividing its area, which is preserved, by its circumference squared. Since $G$ has no cylinder of closed leaves, $a_*\ne0$. The displayed modulus tends to zero and so equals $K_0$ at a later time. At that time the cylinder is disjoint from every cylinder of modulus strictly greater than $K_0$. Hence the complement in the preceding inequality contains $D_*$, which has limiting mass greater than $\varepsilon$. This contradiction proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:levy}]
By Proposition~\ref{prop:thick-mass}, some compact part of a limiting
component receives positive mass along a sequence of times. Applying
Proposition~\ref{prop:thick-levy} to that component gives a Levy cycle
relative to $A$.
\end{proof}

\section{Completion of the proof in the connected case}\label{sec:connected-proof}

\begin{lemma}\label{lem:levy-closure}
A Levy cycle is contained in a stable multicurve that is a Thurston obstruction.
\end{lemma}
\begin{proof}
Take all essential closed preimages, at all depths, of the curves of this cycle, including the cycle itself. They are pairwise disjoint up to isotopy. Indeed each cycle class is a specified degree-one lift of another cycle class, so any two descendants can also be represented as lifts at the same depth of two disjoint cycle curves, using parallel copies if necessary. There are at most $r$ distinct essential classes. Their union is therefore a stable multicurve.

Along the cycle the corresponding entries of its matrix are at least one. If $m$ is the length of the cycle, a diagonal entry of every power $T^{nm}$ is at least one, which implies $\rho(T)\ge1$. Thus the stable multicurve is a Thurston obstruction.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:mainmarked}]
If $\Omega$ is empty, every transition matrix is zero and the identity
markings give the unique realisation up to conformal conjugacy.
Hence suppose that $\Omega$ is nonempty.
We work with the finite marking $A$ from Section~\ref{sec:iteration}.
The argument therefore also proves the connected marked assertion used below.

A Thurston obstruction gives a generalised Thurston obstruction by Proposition~\ref{prop:ordinary-ray}, and Proposition~\ref{prop:ray-dichotomy} excludes a fixed point in this case.

Conversely, suppose there is no realisation. The same dichotomy supplies a generalised Thurston obstruction $G$. If $G$ has a cylinder, Theorem~\ref{thm:cylinder-obstruction} gives a stable multicurve of spectral radius at least one. Otherwise Theorem~\ref{thm:levy} gives a Levy cycle.

Lemma~\ref{lem:levy-closure} turns the Levy cycle into a Thurston
obstruction, so both cases give the desired obstruction.

Proposition~\ref{prop:pullback-convergence} gives uniqueness of the fixed point and convergence of every orbit in the realisable case; Corollary~\ref{cor:unique-realisation} gives uniqueness of the holomorphic realisation up to conformal conjugacy.
\end{proof}

The curves found in the cylinder-free case need not be leaves of the given foliation. They arise as boundary curves of finite covers of a component. The proof produces them by varying the starting structure along the auxiliary ray. It does not by itself show that a fixed curve shrinks along the forward orbit of one starting structure. The additional argument in Section~\ref{sec:canonical} proves that conclusion.

\section{The meromorphic case}\label{sec:meromorphic}

We now deduce Theorem~\ref{thm:meromorphic} from
Theorem~\ref{thm:main}. We first choose coordinates in which the
topological map becomes quasiregular, preserving combinatorial
equivalence and the transition matrices. We then compare topological
and quasiconformal realisations, so that both existence and uniqueness
follow from the general theorem.

\begin{proof}[Proof of Theorem~\ref{thm:meromorphic}]
Let $f\colon\Sigma\setminus\{e\}\to\Sigma$ satisfy the hypotheses of
the theorem, and put $A=\Post(f)$.
Sto\"ilow's factorisation theorem says that, after choosing a complex
structure on the target, a continuous, open, discrete and
orientation-preserving map is holomorphic for a suitable complex
structure on its source; see \cite{LuistoPankka}*{p.~305}.
The parabolic-type hypothesis allows a factorisation with the plane
as source. Thus there are orientation-preserving homeomorphisms
$\phi,\psi\colon\Sigma\to\Ch$, with $\psi(e)=\infty$, and a
meromorphic function $h_0\colon\C\to\Ch$ such that
\[
                         \phi\circ f=h_0\circ\psi.
\]
The homeomorphisms $\phi$ and $\psi$ need not be isotopic relative
to $A$. Choose a smooth orientation-preserving diffeomorphism
$a\colon\Ch\to\Ch$ isotopic to $\psi\circ\phi^{-1}$ relative to
$\phi(A)$; see \cite{Prochorov}*{Remark~2.2.5}.
Set
\[
 \alpha=a\circ\phi,\qquad \beta=\psi,\qquad
 g=\alpha\circ f\circ\beta^{-1}=a\circ h_0.
\]
Then $g\colon\C\to\Ch$ is quasiregular, and $\alpha$ and $\beta$
are isotopic relative to $A$. In particular, they agree on $A$.
Writing $B=\alpha(A)=\beta(A)$, we have
$S(g)=\alpha(S(f))$ and $\Post(g)=B$: the marked orbits correspond,
including their last defined points when they are absconding.
Thus $g$ is post-singularly finite. It has infinite degree, so its
puncture at $\infty$ is not removable, and it satisfies the
hypotheses of Theorem~\ref{thm:main}.

This change of coordinates also preserves Thurston obstructions.
Indeed, for a curve $\gamma$ in $\Sigma\setminus A$,
\[
       g^{-1}(\alpha(\gamma))=\beta(f^{-1}(\gamma)).
\]
The two homeomorphisms induce the same correspondence between
isotopy classes of curves relative to the marked sets. The displayed
identity preserves the degrees of all closed preimages. Hence it
preserves stable multicurves and their transition matrices.

To apply both the existence and uniqueness assertions of
Theorem~\ref{thm:main}, we must compare its notion of realisation with
the topological one. We therefore check that any topological
realisation of $g$ also has quasiconformal markings. Suppose that
$h\colon\C\to\Ch$ is meromorphic and
\[
                         u\circ g=h\circ v,
\]
where $u,v\colon\Ch\to\Ch$ are orientation-preserving
homeomorphisms isotopic relative to $B$, and $v(\infty)=\infty$.
Choose a quasiconformal homeomorphism $u_1$ isotopic to $u$
relative to $B$. Lifting this isotopy gives a homeomorphism $v_1$
such that
\[
 u_1\circ g=h\circ v_1,\qquad
 v_1\simeq v\quad\text{relative to }g^{-1}(B)\cup\{\infty\};
\]
see \cite{Prochorov}*{Corollary~2.1.13}.
Since $B\subset g^{-1}(B)\cup\{\infty\}$, the maps $u_1$ and
$v_1$ remain isotopic relative to $B$.
On $\C\setminus g^{-1}(B)$, the map $v_1$ is locally a
holomorphic inverse branch of $h$ composed with $u_1\circ g$.
It is therefore quasiconformal there, with dilatation bounded by
$K(u_1)K(g)$. The isolated points of $g^{-1}(B)$ in $\C$, and
then the point $\infty$, are removable for this quasiconformal
homeomorphism. Thus $v_1$ is quasiconformal on the sphere.
The condition that the complex dilatation vanish almost everywhere
outside the domain is automatic, since that complement is a single
point.

We may now apply Theorem~\ref{thm:main} to $g$.
If $f$ has no Thurston obstruction, neither does $g$, so $g$
has a holomorphic realisation. Its target is a sphere and its
domain is the complement of one point. Uniformising the sphere
and sending that missing source point to $\infty$ gives a
meromorphic realisation. Composing its two markings with
$\alpha$ and $\beta$ gives a meromorphic realisation of $f$.

Conversely, any meromorphic realisation of $f$ is a topological
realisation of $g$. By the preceding isotopy-lifting argument it
has quasiconformal markings, so Theorem~\ref{thm:main} excludes
a Thurston obstruction for $g$, and hence for $f$.
The same argument applies to any two meromorphic realisations
of $f$. Uniqueness in Theorem~\ref{thm:main} gives a conformal
conjugacy between them. This conjugacy carries one source domain
onto the other. Both are $\C$, so it fixes $\infty$ and is affine.
No additional marked point has been introduced.
\end{proof}

\section{Modifications for rational maps}\label{sec:rational}

We now prove the rational-case assertion following
Theorem~\ref{thm:main}, explaining the two places where the proof
must change when the degree is finite. Let $\Sigma$ be a sphere and let
$f\colon \Sigma\to \Sigma$ be a marked post-critically finite branched covering
of degree $d\ge2$. We use a quasiregular representative. Equivalently,
one can first pull a smooth conformal structure back under the
topological covering in branched charts and choose a smooth marking
of the resulting sphere in the prescribed isotopy class.
Write $P_f$ for the union of the forward orbits of the critical values.
We have $P_f\subseteq A$ and $f(A)\subseteq A$. We exclude the orbifold
signature $(2,2,2,2)$. This occurs precisely when $P_f$ consists of
four points, all critical points are simple, and $P_f$ contains
no critical point.

We first treat the case $\#A=2$. All critical values lie in $A$,
so Riemann--Hurwitz gives
$\#f^{-1}(A)=2d-(2d-2)=2$. Since $A\subseteq f^{-1}(A)$, we have
$f^{-1}(A)=A$. Thus $f$ restricts to a self-covering of the
twice-punctured sphere. Identifying the two marked points with
$0$ and $\infty$, the classification of these coverings gives a
holomorphic realisation $z\mapsto z^e$, where $e\in\{d,-d\}$;
the negative sign occurs when $f$ interchanges the marked points.
The coordinate changes agree on the marked points and are therefore
isotopic relative to them; compare
\cite{Prochorov}*{Lemma~2.1.1 and Proposition~2.2.10(1)}.
Every holomorphic realisation, with the same normalisation of the
marked points, has the form $z\mapsto az^e$, where $a\ne0$.
It is conjugate to $z\mapsto z^e$ by a scaling, since $e\ne1$.
This proves uniqueness. There is no essential simple closed curve,
and hence no Thurston obstruction.

A branched covering of the sphere of degree at least two has at
least two critical values, so $\#A\ge2$. When $\#A=3$ the marked
Teichm\"uller space is a point and there is no essential simple
closed curve. The realisation and uniqueness arguments for three
marked points in Section~\ref{sec:iteration} also apply with the
domain equal to the sphere. Hence suppose $p\defeq\#A\ge4$.

The marked characterisation and convergence theorem are classical
\cite{BCT}*{Theorems~2.1--2.3}. The proof above used infinite degree
twice. It gave strict decrease of distance under pull-back, and it
supplied an essential boundary circle on a component carrying area.
For a branched covering of the sphere both replacements follow from
the same observation about four marked points \cite{BCT}*{Lemma~2.8}.

\begin{lemma}\label{lem:four-preimages}
For some $m\ge1$, every set of four distinct marked points contains a point
with an unramified $f^m$-preimage outside $A$.
\end{lemma}
\begin{proof}
Let $B_n$ consist of the points of $A$ all of whose unramified
$f^n$-preimages lie in $A$. Every preimage of a point outside $A$ is
unmarked and unramified. Thus $B_{n+1}\subseteq B_n$. The sequence stabilises at a set $B$,
which contains every unramified preimage of every point of $B$.
Counting with multiplicities and applying Riemann--Hurwitz gives
\[
 d\,\#B \le \#B+2\sum_{x\in \Sigma}(\deg_x f-1)
           =\#B+4(d-1),
\]
since a ramified preimage of degree $e$ contributes at most $2(e-1)$.
Hence $\#B\le4$. Equality would force all critical points to be simple,
all critical values to belong to $B$, and the unramified preimages of
$B$ to be precisely $B$. In particular $B$ is forward invariant and
contains $P_f$. A point of $B\setminus P_f$ would have $d^n$ distinct
unramified preimages in $B$ for every $n$, which is impossible. Thus
$B=P_f$ and contains no critical point, giving the excluded signature.
Hence $\#B\le3$. Choose $m$ with $B_m=B$.
\end{proof}

\subsection*{Contraction}
Consider the holomorphic representative $h$ of $f^m$ between the
corresponding marked spheres. Equality in the area norm for the
pushforward of a nonzero differential $\eta$ would imply
$\eta=b\,h^*Q$, where $Q=h_*\eta$ and $b>0$, by the inverse-branch
argument of Lemma~\ref{lem:strict-pullback}. A nonzero integrable
quadratic differential on a marked sphere has at least four simple
poles, all marked, because its divisor has degree $-4$. By
Lemma~\ref{lem:four-preimages} one of these poles has an unmarked
unramified preimage. There $\eta$ would have a simple pole. This
contradiction gives strict decrease for $\sigma^m$. If an orbit is
bounded, applying the proof of Proposition~\ref{prop:pullback-convergence} to
$\sigma^m$ gives a unique attracting fixed point of that iterate.
Commutation makes it a fixed point of $\sigma$, and the intervening
iterates converge to the same point. Otherwise Lemma~\ref{lem:ray}, applied to
$\sigma$ itself, gives the required generalised obstruction.

\subsection*{Finding an essential boundary circle}
The annulus calculation of Section~\ref{sec:cylinders} and the area
comparison of Section~\ref{sec:area} apply as before. Choosing an inverse sheet in Section~\ref{sec:component} is now
simpler: a disc receiving mass $a$ has at most $d^k$ inverse sheets
at depth $k$, so one receives at least $a/d^k$. We still need to show
that the resulting limiting component has a boundary circle which is
essential on the original marked surface.

Put $J\defeq(p-3)(1+\lfloor\log_2(p-2)\rfloor)$ and take the covers
to depth $J+m$. We need an essential circle at level $J$ to start the
chain of $J$ successive maps towards the target. Suppose that all the boundary
circles of the embedded bordered surface at level $J$ are trivial or
peripheral. As in Section~\ref{sec:component}, the surface cannot lie
inside a disc containing at most one marked point. Its complementary regions
are therefore discs with at most one marked point each. Loops in the bordered
surface generate the fundamental group of the sphere minus $A$.
It follows that its whole inverse image under the next $m$ maps is
connected: all permutations of the sheets arising by continuation
can already be realised by loops in the bordered surface. The selected
bordered surface at level $J+m$ covers the one at level $J$, so it is
that whole inverse image.

The compactified component at level $J$ is a sphere and its nonzero
limiting differential has at least four simple poles. Each lies at an
added point. The winding formula \eqref{eq:cap-turning} gives divisor
count $-1$ in the complementary disc at each of these ends, so that disc
contains a marked point $a$. Take any unramified preimage $x$ of $a$ under the
$m$ maps. The inverse disc containing $x$ maps with degree one:
the only possible branch value in the target disc is $a$, and each
component over the punctured disc is a cyclic cover. Its boundary
thus corresponds to a simple pole at level $J+m$. The winding formula
again puts a marked point in this inverse disc. By forward invariance the marked point
maps to $a$, whose only preimage in the disc is $x$. Thus $x$ is marked.
This holds for each of four distinct marked points $a$, contradicting
Lemma~\ref{lem:four-preimages}. The essential circle at level $J$ now gives a Levy cycle by
\eqref{eq:component-degree} and the disjointness argument in
Section~\ref{sec:component}. This completes the finite-degree proof.

\section{Reduction to the connected case}\label{sec:disconnected}

We prove Theorem~\ref{thm:disconnected} by induction on the number
of components. We first make the map holomorphic on one component,
then apply induction to the first return to the remaining components.
The resulting structure is finally extended to the whole surface.
Throughout the proof, markings distinguish the individual components
and the points of $A$. For a component $X$ of
$\Sigma$, write $A_X\defeq A\cap X$ and $\Omega_X\defeq\Omega\cap X$.
The construction of Section~\ref{sec:iteration} defines the pull-back
$\sigma$ on the product
of the marked Teichm\"uller spaces. On each source component we pull
back the target structure where the map is defined and keep the
prescribed structure on its complement. Lemma~\ref{lem:lifts} lifts and extends a marking isotopy on each
source component separately. In
particular, a fixed point is equivalent to a holomorphic realisation.
As in Theorem~\ref{thm:main}, the source marking must have zero
complex dilatation almost everywhere on the complement of the
domain.

\subsection*{Straightening the map on one component}
Suppose first that $f$ has no obstruction. We shall produce a fixed
point by induction on the number of components of $\Sigma$. For a single
component the assertion follows from Theorem~\ref{thm:main} and
the rational case proved in Section~\ref{sec:rational}, including the
two-point case just discussed there. We also allow an empty domain in the
induction. On a component disjoint from the domain, pull-back just
prescribes its reference structure.

Choose a component $C$ and write $B\defeq \Sigma\setminus C$. Keep the given
complex structures on $B$. On $C$ retain the part of the map
whose image is again in that component:
\[
       f_C\colon V\to C,\qquad V\defeq \Omega\cap C\cap f^{-1}(C).
\]
It is of finite type, with marked points $A_C$. Indeed, the restriction
to source and target in $C$ keeps whole components of the regular
covering.
An isolated puncture of $V$ is also an isolated puncture of $\Omega$ in
$C$, since a point of $\Omega$ mapping to $B$ has a neighbourhood mapping
to $B$.

An obstruction for $f_C$ would give one for $f$. To see this, choose an
irreducible diagonal block of its matrix of spectral radius at least
one, and retain the curves in that block. Each of these curves occurs
as an essential lift of another curve of the block. Consequently, a
descendant at depth $j$ can also be represented as a lift of a block
curve at every depth greater than $j$. Any two descendants for the
full map can therefore be represented at the same depth by lifts of
the original disjoint curves. Their isotopy classes are disjoint.
There are only finitely many distinct classes on the marked surface,
since they are pairwise disjoint and essential. Together they form a
stable multicurve, and its matrix contains at least the entries of the
chosen block.

We now realise $f_C$. Its reference structure must also account for
the parts of the original map that leave this component.
On the open pieces of $C$ that map to $B$, take
the pull-back of the given structure on $B$. Elsewhere on $C$ keep
the original structure. This measurable structure has bounded
dilatation because $f$ is quasiregular. For proper nonempty $V$ we use Theorem~\ref{thm:main}. When $V=C$,
the cycle hypothesis places us in the rational case treated in
Section~\ref{sec:rational}. If $V$ is empty we use the
chosen structure itself and the identity markings. In each case we
obtain a representative $g$ of the full marked map, using the two
markings of $C$ and the identity on $B$. The representative is
holomorphic on \emph{every} part of its domain in $C$. On the pieces
returning to $C$ this is the connected realisation. On the pieces
going to $B$ it follows from the exterior condition for $f_C$, since
there we prescribed exactly the structure pulled back from $B$.
On $C\setminus \Omega$ the source marking is conformal almost everywhere
in the original structure. Thus it also satisfies the required
condition outside the domain of the full map. We identify the
components and their marked points by these markings, and write $\Omega_g$ for the
new domain. The two markings are isotopic relative to $A$, so they
identify essential lifts and their degrees.

\subsection*{The first return to the remaining components}
For $x\in B$ let $n(x)$ be the least positive integer for which
$g^{n(x)}(x)$ is defined and lies in $B$, when there is such an
integer. Write $D$ for the set of these points and
$F\colon D\to B$ for their first return. The return time is locally
constant on $D$. After the first step of a return, every remaining
step starts in $C$, where $g$ is holomorphic. Thus $F$ has dilatation
bounded by that of $g|_{\Omega_g\cap B}$, however large $n(x)$ may be.

\paragraph{Finite type.}
The marked points for $F$ are $A\cap B$. They are forward invariant wherever
the return is defined. A disc in $B$ avoiding the marked points is evenly
covered: follow the inverse sheets along each finite first-return
itinerary. Intermediate points avoid the marked points by forward invariance,
and choices of a first-return itinerary give disjoint sheets.

To finish checking that $F$ is of finite type, we must also exclude
isolated removable singularities. On a punctured disc about an
isolated missing point of $D$, the return time is a single integer $n$.
If $F=g^n$ extended over its centre, its valence on a smaller punctured
disc would be bounded. Each iterate $g^j$, $1\le j\le n$, would also
have bounded valence there, because points with the same $j$th image
have the same $n$th image. Each of these iterates is quasiregular of bounded
dilatation for this fixed $n$. Bounded valence gives finite area in
the compact target, hence a removable puncture (in the pulled-back
structure this is the usual finite-area removal theorem). At the
first undefined step, the preceding iterate is defined and locally a
branched covering; for the first step this iterate is the identity.
A small punctured neighbourhood of its value is therefore in $\Omega_g$,
and the extension of the next iterate forces $g$ to have a limit at
that value. This would be an isolated removable singularity of $g$.
Thus $F$ is a map of finite type.

\paragraph{Cycles of entire components.}
Consider now a component of $B$ on which the return is defined
everywhere. The itinerary is constant on that component. The first
map covers the whole next component by compactness and openness,
so the second map, if required, is also everywhere defined there.
Continuing along the itinerary shows that a cycle of components on
which $F$ is everywhere defined comes from such a cycle for $g$, with
the intermediate visits to $C$ omitted. The composite around the cycle
is the same map. On a full cycle Lemma~\ref{lem:lifts} lifts the isotopy between the
two markings through the successive branched coverings relative to the marked points. Thus the
returns for $g$ and $f$ are themselves marked equivalent and have the
same degree and post-critical orbifold. Hence the cycle hypothesis passes to $F$.

\subsection*{Transferring an obstruction for the first return}
Suppose that
$\Gamma_B$ were a stable multicurve for $F$ with matrix $R$ of
spectral radius at least one. Choose disjoint representatives. In $C$
adjoin the essential closed lifts of these representatives under
\emph{first landing} in $B$. Here the landing time is the least
positive time at which an orbit starting in $C$ reaches $B$.
Distinct landing times have disjoint domains, and lifts at the same
time are disjoint. The added curves thus give only finitely many
isotopy classes. Their union with $\Gamma_B$ is stable under $g$.
Indeed, extending a landing itinerary backwards by one step gives
another first landing if that step starts in $C$, and a first return
if it starts in $B$. The same description covers one-step lifts of
the original curves. A peripheral or inessential intermediate lift
cannot have an essential closed lift, by
Lemma~\ref{lem:finite-disc-lift}.

We compare the two transition matrices by expanding each return
into its individual steps. Let $T$ be the matrix of this larger
multicurve. For
$\alpha,\beta\in\Gamma_B$, each contribution to $(R^k)_{\alpha\beta}$
is a chain of closed lifts for $g$, cut at its successive visits to
$B$. Its weight is the product of the reciprocal degrees of its
one-step lifts. The visits uniquely specify the cuts, including the
number $k$ of returns. Consequently
\[
        \sum_{k\ge0}(R^k)_{\alpha\beta}
            \le \sum_{n\ge0}(T^n)_{\alpha\beta}.
\]
The inequality also holds for infinitely many parallel lifts by
summing nonnegative terms. If $\rho(T)<1$, the series on the right
converges for every pair of classes, whereas $\rho(R)\ge1$ precludes
entrywise convergence of the series on the left. We have found an
obstruction for $g$, and hence for $f$, a contradiction.

\subsection*{Recovering a fixed point}
Before applying induction, we must specify the complex structure to
keep on the complement of the return domain. On $B\setminus D$
we prescribe the structure as follows. At a point outside $\Omega_g$ use the original structure on
$B$. At any other point of $B\setminus D$ the first image lies in $C$
and never reaches $B$ again. There use the pull-back of the straightened
structure of $C$ by the first step of the orbit. This prescription has bounded
dilatation. Extending it by the original structure on $D$ gives a
reference surface to which the induction hypothesis applies. Changing
this reference by a quasiconformal marking preserves the
quasiregularity of $F$.

The induction hypothesis gives a fixed marked structure for $F$ on $B$.
Take a representative and extend it to $C$ as follows. At a point of
$C$ whose orbit lands in $B$, pull this representative
back by the first-landing map. At every other point of $C$ use the
straightened structure. All first-landing maps out of $C$ are
holomorphic in the straightened structures, so the resulting
measurable structure has a single dilatation bound on their union.
One step of pull-back gives exactly this structure on $C$: if the orbit
lands in $B$, its itinerary begins with that step, and otherwise the
structure was already preserved, with the prescribed value off $\Omega_g$.
On $D$ the same calculation gives the pull-back by $F$. On
$B\setminus D$ it gives precisely the exterior structure just
prescribed. Its class on $B$ is fixed by the return equation, so
these component structures together represent a fixed point for $g$. Composing the two markings of
its realisation with those used to obtain $g$ gives a realisation of
$f$. The source markings are conformal almost everywhere on the
complements of their respective domains.

\subsection*{Convergence and the converse}
It remains to prove uniqueness and convergence, and to exclude a
fixed point when an obstruction is present.
Give $\prod_X\Teich(X,A_X)$ the maximum of the component distances.
Pull-back is nonexpanding in this metric. For a source component $X$
with $\Omega_X\subsetneq X$, the derivative of the corresponding coordinate of the pull-back map
has norm strictly less than one at each point. For $\Omega_X=\varnothing$
the coordinate is constant. Otherwise the dual derivative sends a
quadratic differential on $X$ to its pushforwards on the target
components, whose area norms are added. Equality for a nonzero
differential would give equality in the triangle inequality over the
inverse branches on each target receiving mass. As in
Lemma~\ref{lem:strict-pullback}, analytic continuation would then
put the same positive amount of area on every sheet of a regular
covering component. Each such component has infinitely many sheets,
by the islands property applied on $X$ to the pieces mapping into
that target component. Finite area excludes
equality, and finite dimensionality gives the strict norm bound.

On a component mapped in its entirety the pull-back map depends only on
the structure on the component containing its image. Following these
maps, one reaches either a proper domain or a cycle of maps defined
on entire components. In the first case the derivative includes a
factor of norm
less than one at the proper domain. In the second case
Section~\ref{sec:rational} gives such a factor after a suitable
iterate of the return on the periodic sphere (a zero-dimensional
factor is constant). There are finitely many components. Hence for
some $N$ the derivative of every coordinate of $\sigma^N$ has norm
less than one at each point. Integration along a product geodesic
gives strict decrease of the distance between distinct points. The
product has compact closed balls. As in the proof of
Proposition~\ref{prop:pullback-convergence}, any fixed point of $\sigma$ is
therefore unique and attracts all $\sigma^N$-orbits. Nonexpansion then
gives convergence of every $\sigma$-orbit.

Finally, if a stable multicurve has matrix $T$ of spectral radius
$\lambda\ge1$, choose a nonzero vector $v\ge0$ with $Tv=\lambda v$.
Start with disjoint annuli of moduli at least $Mv_\alpha$ on its
positive coordinates, where $M$ is arbitrarily large. Such annuli can
be inserted simultaneously on the marked components of a representative of~$\tau$. After $k$ steps
their lifts give the lower bound $M\lambda^kv_\alpha$ for
$\Mod_{\sigma^k\tau}(\alpha)$, by the annulus calculation in
Section~\ref{sec:ray}. At a fixed point the supremum of the annulus
moduli in each essential class is finite. Taking $M$ sufficiently
large contradicts convergence to this fixed point.

\subsection*{Uniqueness of the holomorphic realisation}
Let $h_i\colon W_i\to X_i$, with markings $\phi_i,\psi_i$ for $i=1,2$,
be two realisations. We use the markings to match components, and
write $B_i=\phi_i(A)=\psi_i(A)$ for the marked sets. Uniqueness of the
fixed point gives a conformal isomorphism $a\colon X_1\to X_2$ with
$a\circ\phi_1$ isotopic to $\phi_2$ relative to $A$. As in
Corollary~\ref{cor:unique-realisation}, we obtain a conformal
isomorphism $b\colon X_1\to X_2$ with
\[
 b(W_1)=W_2,\qquad h_2\circ b=a\circ h_1 \quad\text{on }W_1,
\]
and $a^{-1}\circ b$ is isotopic to the identity relative to $B_1$.
For clarity, the lifting lemma is applied on each source component
in turn to the part of the domain mapping into each target component.
The adjustment at each application fixes the complement of that
part, so the previously obtained relations are preserved. The
resulting map $b$ is conformal on $W_1$ by the functional relation
and conformal almost everywhere off $W_1$ by the exterior
condition on the source markings.

Call a component exceptional if removing its marked points leaves
a nonhyperbolic surface. These components are the spheres with at most
two marked points and the unmarked tori. We say that a source component
maps into a target component if some part of its domain maps there.
Suppose the target is exceptional. A component of the covering over
the target minus its marked points is conformally a sphere, a torus,
$\C$, or $\C^*$. Its univalent inclusion into the compact source
component extends over the punctures by finite-area removability,
as in Lemma~\ref{lem:finite-disc-lift}. The extended inclusion is
injective and hence onto. Thus this covering component is the source
component minus at most two points, or the whole torus. It contains no
marked source point, by forward invariance. Consequently the source
is exceptional, and its entire domain maps into this one target
component, since the covering component is dense.

We now choose one conformal comparison on each pair of corresponding
components, always in the isotopy class of $a$ relative to the marked
points. On a component with hyperbolic marked complement, $a=b$ as in
Corollary~\ref{cor:unique-realisation}, and every image lies in a
component with hyperbolic marked complement. Use $a$ on these
components. On an exceptional component with empty domain, or one
whose images all lie in components with hyperbolic marked complement,
use $b$. This choice already intertwines the maps on the domains
of all components considered so far.

Each remaining exceptional component maps into a single exceptional
component. Following these arrows either reaches a component where
the comparison has already been chosen or enters a cycle.
An exceptional torus mapping to an exceptional target must cover an
unmarked torus on its whole domain, so a cycle containing a torus is
excluded by the hypothesis on return maps. For an arrow between
exceptional spheres, the number of marked points cannot decrease.
Indeed, a target with at most one mark has only the trivial connected
cover over the complement of its marks. Over a twice-punctured
sphere the covering is either finite, in which case the map extends
over the punctures, or universal, with source $\C$. The finite-type
condition excludes omitting any removable point from the domain.
Thus the only proper-domain arrow between exceptional spheres is the
universal covering of the twice-punctured sphere. It goes from a sphere
with at most one mark to a sphere with two. It follows that all
arrows in a cycle of exceptional spheres are defined on whole spheres,
and all the spheres have the same number of marks. With at most one mark
the return would have degree one, so the cycle must have two marks
on each sphere.

Consider a cycle of $m$ such spheres, indexed by
$j=0,\ldots,m-1$ with indices taken modulo $m$. On each sphere,
choose coordinates in the two realisations that send corresponding
marks to $0$ and $\infty$. Since all critical values are marked,
the two maps from sphere $j$ to sphere $j+1$ have the form
$z\mapsto c_{i,j}z^{e_j}$, for $i=1,2$, with $c_{i,j}\ne0$.
The signed exponent $e_j$ is the same in both realisations: its
absolute value is the degree, and its sign records whether the maps
exchange the two labels. To intertwine the maps, the comparison
$z\mapsto s_jz$ on sphere $j$ must satisfy
\[
 s_{j+1}=\frac{c_{2,j}}{c_{1,j}}s_j^{e_j}\qquad (0\le j<m).
\]
After one circuit these equations give $s_0=D s_0^E$ for a
constant $D\ne0$, where $E=\prod_{j=0}^{m-1}e_j$.
The return map has degree $|E|\ge2$, so the equation has a solution
in $\C^*$. The successive equations then determine the scalings on
the cycle. Each sends the corresponding marks to one another and is
isotopic to $a$ relative to them.

For every other remaining component we now work backwards from
its target. If the comparison $c$ has already been chosen on that
target, it is isotopic to $a$ relative to the target marks.
Apply Lemma~\ref{lem:lifts} to the restrictions of $h_1$ and $h_2$
from the source component in question, using the existing source
comparison $b$ and replacing the target comparison $a$ by $c$.
This gives a new source comparison that intertwines the maps with
$c$ on the target. It is conformal on the domain by the functional
relation, and extends conformally across the finitely many points
outside that domain. The relative set in the lifting lemma contains
the source marks by forward invariance, so the new comparison remains
isotopic to $a$ relative to those marks. There are finitely many
components, and the choices on the cycles and on the components
already treated allow us to exhaust them in this way. The resulting
component maps give a single conformal conjugacy between $h_1$ and
$h_2$. This completes the proof of Theorem~\ref{thm:disconnected}.

% Canonical-obstruction section, incorporated from the 25 November addendum.
% Author-approved unmarked working text; this is not a verification claim.
% Historical scope/source audit:
% Thurston/work/Paper-revision-2026-11-26/canonical-review.md
% Current editorial scope and limitations: v8-exposition/parts/part-3-review.json.
% Amano's Theorem 2.2 was checked in arXiv:2212.04691; the published
% theorem numbering has not been checked. The bibliography retains this qualification.
\section{Essential curves under Thurston iteration}\label{sec:canonical}

The preceding sections show that failure of realisation produces an
obstruction. We now describe what happens along the pull-back orbit
of a single starting structure. In the non-realisable case, some fixed
curve classes shrink along the whole orbit, and the collection of all
such classes is itself an obstruction.

We return to the connected transcendental setting. Thus
$f\colon\Omega\to\Sigma$ is a quasiregular map of finite type,
$\Omega$ is a nonempty proper open subset of the compact connected
surface $\Sigma$, and $A\supset S(f)$ is finite with
$f(A\cap\Omega)\subset A$. By Lemma~\ref{lem:marked-hyperbolic},
$2g-2+\#A>0$. We use the marked pull-back map $\sigma$
constructed there. As in the connected
case above, every connected component of the covering over the regular
values has infinite degree.

Fix $\tau_0\in\Teich(\Sigma,A)$, write $\tau_n\defeq\sigma^n\tau_0$,
and choose representatives $(X_n,\phi_n)$ by successive pull-backs.
Consider the set
\[
 \Gamma_{\mathrm{can}}(f)\defeq
 \bigl\{\gamma:\gamma\text{ is an essential simple curve class and }
       \Mod_{\tau_n}(\gamma)\longrightarrow\infty\bigr\}.
\]
Equivalently, the hyperbolic length of the geodesic in each such
class tends to zero. This is the definition of the canonical
obstruction in the classical setting~\cite{Pilgrim}.

\begin{theorem}\label{thm:canonical}
The set $\Gamma_{\mathrm{can}}(f)$ is independent of $\tau_0$.
It is empty if $f$ is realisable. Otherwise it is a Thurston
obstruction. In particular, if $f$ is not realisable, there is a fixed
essential curve class whose hyperbolic length tends to zero along
the full pull-back orbit of every starting structure.
\end{theorem}

The main theorem gives an obstruction when $f$ is not realisable.
To obtain the conclusion about a fixed curve along the whole orbit,
we distinguish two cases. The annulus calculation settles an
irreducible part of the obstruction whose spectral radius is greater
than one. If its spectral radius is one, its curves may retain bounded
modulus. If the moduli remain bounded, we shall find a Levy cycle
elsewhere, and then show that one fixed cycle shrinks along the
whole orbit.

\subsection{An extremal annulus problem}
Choose an irreducible diagonal block $H$ of an obstructing matrix
with spectral radius $\lambda\ge1$. Write its classes as
$\gamma_1,\ldots,\gamma_s$, and consider only successive closed
lifts whose classes remain in this block. Put $M_n(i)\defeq\Mod_{\tau_n}(\gamma_i)$ and
$\Delta\defeq d_{\Teich}(\tau_0,\tau_1)$. Nonexpansion gives
$d_{\Teich}(\tau_n,\tau_{n+j})\le j\Delta$. A path of $j$ lifts from
$\gamma_h$ to $\gamma_i$, of total degree $d$, therefore gives
\begin{equation}\label{eq:canonical-path}
 M_n(i)\ge e^{-2j\Delta}M_{n+j}(i)
          \ge e^{-2j\Delta}d^{-1}M_n(h).
\end{equation}
Irreducibility shows that the $M_n(i)$ are mutually comparable,
with constants independent of $n$.

Let $w$ be a positive left Perron vector of $H$, and put
$c_i\defeq\sqrt{w_i}$. For $\tau=[(X,\phi)]$ define
\[
 B(\tau)\defeq\sup\sum_{i=1}^s c_i^2\Mod(C_i),
\]
where the $C_i$ are disjoint embedded annuli in $X\setminus\phi(A)$
whose core curves represent $\phi(\gamma_i)$;
an annulus may be omitted and then contributes zero. Thus we maximise
a weighted sum of moduli over systems of disjoint annuli. Strebel's
extremal theorem gives a Jenkins--Strebel differential $q_{X,\phi}$ whose
closed-leaf cylinders attain this supremum and whose area is $B(\tau)$.
Every nonempty cylinder of class $\gamma_i$ has circumference $c_i$,
and every representative of $\gamma_i$ has $q_{X,\phi}$-length at least $c_i$,
including when that cylinder is absent; see
\cite{StrebelQD}*{Theorem~21.10} and the explicit zero-modulus case in
\cite{Amano}*{Theorem~2.2 in the arXiv version}.

Write $B_n\defeq B(\tau_n)$ and $q_n\defeq q_{X_n,\phi_n}$. If $U$ is an
annulus of class $\gamma_i$ on $X_{n+j}$, use a coordinate $z=x+iy$
with $x\bmod1$ and $0<y<m\defeq\Mod(U)$. For
$q_{n+j}=\varphi(z)\,\dif z^2$, the length bound on each horizontal
circle gives
\begin{equation}\label{eq:canonical-excess}
 0\le\int_U (|\varphi|^{1/2}-c_i)^2\,\dif x\,\dif y
       \le\int_U|q_{n+j}|-c_i^2m.
\end{equation}
Lift all extremal cylinders on $X_n$ through $j$ steps in the block.
The resulting annuli are disjoint. If $v$ lists the original cylinder
moduli, their summed moduli by class form $H^jv$. Summing the area
lower bounds in~\eqref{eq:canonical-excess}, and using
$w^{\mathsf T}H^j=\lambda^jw^{\mathsf T}$, gives
\begin{equation}\label{eq:canonical-gain}
 B_{n+j}\ge\lambda^jB_n,
 \qquad c_i^2M_n(i)\le B_n\le\sum_h c_h^2M_n(h).
\end{equation}
The same calculation applies to infinitely many lifts by taking
nonnegative sums.

These estimates distinguish the case where the annulus moduli grow
without bound from the case where they stay bounded. If $B_n$ is unbounded, it tends to infinity, and
\eqref{eq:canonical-path}--\eqref{eq:canonical-gain} show that every
class of the block belongs to $\Gamma_{\mathrm{can}}(f)$. This always
happens when $\lambda>1$. It remains to consider $\lambda=1$ with
$B_n$ bounded. Then each $M_n(i)$ is bounded above and away from zero,
and $B_{n+j}-B_n\to0$ for every fixed $j$.

\subsection{The case of bounded annulus modulus}
We will use the argument with limiting covering maps from
Section~\ref{sec:component}. Use the same number of pull-backs:
\[
 r=3g-3+\#A,\qquad D=4g-2+\#A,\qquad
 b=\lfloor\log_2D\rfloor,\qquad k=1+r(b+1).
\]
Since $B_n\ge B_0>0$, some extremal cylinder has modulus bounded
away from zero. After passing to a subsequence, its class is a fixed
$\gamma_h$ and its modulus tends to $m_*>0$. Choose a path of $k$
individual lifts in the block. Its degrees are fixed, so the moduli
of the successive lifted annuli are also bounded above and away
from zero. Choose coordinates with horizontal period one so that
the middle circles correspond under the covering maps.

The excess in~\eqref{eq:canonical-excess} on any one of these annuli
is at most $B_{n+j}-B_n$, since the area lower bounds for all lifted
annuli sum to $B_n$. The area bound gives locally uniform
subsequential limits of the coefficients of $q_{n+j}$ on smaller
annuli. Their absolute values are the positive constants $c_{i(j)}^2$,
where $i(j)$ is the class at level $j$. Thus the limiting coefficients
are themselves nonzero constants. On corresponding ordinary discs,
the limiting differentials are proportional under pull-back. The
proportionality constants may be complex.

We first show that the annulus at level zero survives in a component
of the limiting surface.
The upper bound for $M_n(h)$ bounds the hyperbolic geodesic length
of $\gamma_h$ away from zero, by the collar lemma. Its middle circle
has bounded ambient hyperbolic length, since inclusion of the annulus
decreases hyperbolic lengths. For a sufficiently small Margulis
constant $\varepsilon$, this circle contains a point of injectivity
radius at least $\varepsilon$: otherwise it would lie in one thin
component, necessarily a collar whose core curve has length less than the lower
bound just obtained. Rotate the cylinder coordinate to place that
point at the origin.

Every fixed closed subannulus stays within bounded hyperbolic
distance of this point. After passage to a stable limit in moduli
space, these subannuli therefore lie in compact subsets of the smooth
part of one component. Their parametrisations converge locally.
The limit is nonconstant, since a constant limit would put the
essential middle circle in a coordinate disc for large $n$; by
Hurwitz's theorem it is an embedding. The area bound supplies an
integrable limiting differential $Q$, which in the annulus coordinate
is $c_h^2\,\dif z^2$. A small disc in this annulus consequently has
compatible inverse sheets through all $k$ actual maps, with nonzero
proportional limiting differentials.

We can now use the continuation argument of
Section~\ref{sec:component}. Its input is precisely a nonzero
differential on an ordinary disc, compatible inverse sheets, and
bounded area at the finitely many levels. To recall the relevant
steps, remove from the target component its marked points, node
branches and zeros of $Q$, and one additional ordinary point if
necessary to give it an end. Call the resulting surface $P$.
Pass to a subsequence so that, for each based loop, whether its lift
is closed no longer changes. These choices determine nested connected
covers $L_j\colon P_j\to P$. Every fixed compact piece of
these covers occurs on the actual surfaces $X_{n+j}$, compatibly
with the one-step maps, because the finitely many identifications
between its lifted coordinate discs have stabilised.

The area bound gives limiting differentials $R_j$ on $P_j$.
The proportionality on the chosen disc extends by the identity
theorem to $R_j=a_jL_j^*Q$ with $a_j\ne0$. Each sheet over that
disc carries the same positive area, so $L_j$ has finite degree.
Filling its ends gives compact surfaces and holomorphic maps $h_j$,
with $R_j=(a_j/a_{j-1})h_j^*R_{j-1}$. Compact subsurfaces obtained
by cutting off the ends, together with their full finite lifts, occur
simultaneously on the actual surfaces. Only these subsurfaces and
their collars are placed
there; the filled discs belong to the abstract compactifications.

The boundary-circle argument of Section~\ref{sec:component} applies
without change. The order bound~\eqref{eq:cap-order} uses bounded
area, integrability at the ends, and the genus and number of marked
points of the actual surfaces. The essential-circle argument uses
the infinite degree of each connected one-step covering. It gives,
after a subsequence, an end at level $k-1$ whose boundary circle is
essential on every actual surface. Its images at levels $j<k$ remain
essential by Lemma~\ref{lem:finite-disc-lift}.
Write their classes as $\alpha_{j,n}$. Arbitrarily long compact
annuli about these ends occur on the actual surfaces, and hence
\begin{equation}\label{eq:canonical-moving}
 \Mod_{\tau_{n+j}}(\alpha_{j,n})\longrightarrow\infty
       \qquad(0\le j<k).
\end{equation}
The order formula for pull-back, as in~\eqref{eq:component-degree},
bounds the product of the intervening local degrees by $D$.
Neither the order calculation nor the finite-area argument requires
the nonzero constants $a_j$ to be positive real numbers.

The bound $d_{\Teich}(\tau_n,\tau_{n+j})\le k\Delta$ transfers
\eqref{eq:canonical-moving} to the same surface $X_n$. The
intersection inequality~\eqref{eq:intersection-modulus} makes all
these classes disjoint or equal for large $n$. At most $b$ of the
intervening degrees exceed one, so there are $r$ consecutive maps
of degree one. The corresponding $r+1$ classes cannot all be
distinct. A shortest segment between repetitions gives a Levy
cycle $\mathcal C_n$, and
\[
 \min_{\gamma\in\mathcal C_n}\Mod_{\tau_n}(\gamma)
       \longrightarrow\infty.
\]
The cycles may still depend on $n$. We address this remaining issue
next.

\subsection{Keeping a fixed curve class}
For any fixed Levy cycle $\mathcal C$, put
$m_{\mathcal C}(\tau)\defeq\min_{\gamma\in\mathcal C}\Mod_\tau(\gamma)$.
Lifting annuli around the cycle gives
$m_{\mathcal C}(\sigma\tau)\ge m_{\mathcal C}(\tau)$.
Thus the least modulus of a fixed cycle cannot decrease under
pull-back.

Discard the initial cycles in the preceding sequence whose least
modulus is at most one. Any finite collection of the remaining
cycles can be compared at a common later time, when every curve
has modulus greater than one. The intersection inequality makes
their union a multicurve of at most $r$ classes. Thus the union of
all these cycles also has at most $r$ classes. There are only
finitely many cyclic lists of distinct classes in this set. One
cycle occurs along a subsequence with least modulus tending to
infinity. Monotonicity gives the same limit along the full orbit
for that fixed cycle.

\begin{proof}[Proof of Theorem~\ref{thm:canonical}]
Two pull-back orbits stay within their initial Teichm\"uller
distance. Quasiconformal distortion of modulus therefore shows that
a fixed curve class has modulus tending to infinity along one orbit
if and only if it does along the other. This proves independence of
the starting structure. If $f$ is realisable, we
may start at a fixed point, so $\Gamma_{\mathrm{can}}(f)$ is empty.
Otherwise Theorem~\ref{thm:mainmarked} supplies an obstruction. The
preceding argument puts either an irreducible block of spectral
radius at least one or a Levy cycle in $\Gamma_{\mathrm{can}}(f)$.

The intersection inequality and the bound $r$ show that this set
is a multicurve. It is stable: an essential lift $\alpha$ of a
member $\beta$, of degree $d$, satisfies
\[
 \Mod_{\tau_{n+1}}(\alpha)\ge d^{-1}\Mod_{\tau_n}(\beta)
                      \longrightarrow\infty.
\]
Its matrix contains the chosen block, or dominates the permutation
matrix of the Levy cycle on those classes. In either case its
spectral radius is at least one.
\end{proof}

The theorem concerns fixed curve classes. A uniform lower bound
for the hyperbolic lengths of all other classes, allowing the
class and iterate to vary together, is a further assertion.
For a related use of equality in an extremal annulus problem in
the classical setting, see~\cite{Selinger}*{proof of Theorem~5.2}.

\bibliographystyle{amsalpha}
\bibliography{TranscendentalThurston_v9}
% Keep the author addresses with the final references.
\enlargethispage{2\baselineskip}
\end{document}